\documentclass[11pt]{article}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{fullpage}
\usepackage{array,float}
\usepackage{enumitem}
\usepackage{hyperref}
\usepackage{aliascnt}

\newtheorem{theorem}{Theorem}
\makeatletter
\@addtoreset{theorem}{section}
\@addtoreset{theorem}{subsection}
\makeatother
\renewcommand{\thetheorem}{\ifnum\value{subsection}=0 \thesection\else\thesubsection\fi.\arabic{theorem}}
\newcommand{\sharedtheorem}[2]{\newaliascnt{#1}{theorem}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{corollary}{Corollary}
\sharedtheorem{conjecture}{Conjecture}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{remark}{Remark}
\sharedtheorem{example}{Example}
\newtheorem{introtheorem}{Theorem}

\newcommand{\K}{\Bbbk}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\HH}{\operatorname{HH}}
\newcommand{\KQ}{\K_Q[x]}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\ob}{\operatorname{ob}}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\GL}{GL}

\title{Components of the moduli of four-dimensional AS-regular algebras through quantum polynomial rings}
\author{Colin Ingalls \and Ravali Nookala}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study the irreducible components of the moduli of four-dimensional quadratic AS-regular algebras that contain quantum polynomial rings $\KQ=\K_Q[x_1,x_2,x_3,x_4]$, where $Q$ lies in the torus $T=\Gm^6$ of parameters. The closure of the quantum polynomial rings is one component. We show that exactly four other components contain $\KQ$ for a set of $Q$ of dimension at least three, and that there are exactly eleven for which this set has dimension two. To find them we compute the graded Hochschild cohomology $\HH^2(\KQ)_0$ for every $Q$, using Grimley's computation for the Koszul dual and Keller's isomorphism, and we stratify $T$ by its support. Using a corrected form of Grimley's formula for the Gerstenhaber bracket, we show that in a suitable basis the bracket $\HH^2\times\HH^2\to\HH^3$ in internal degree zero is a logarithmic form of the Schouten--Nijenhuis bracket, in which $Q$ only determines which weights are present in $\HH^3$.
\end{abstract}

\tableofcontents

%======================================================================
\section{Introduction}

A four-dimensional quadratic AS-regular algebra $T(V)/(R)$ is given by a six-dimensional space of relations $R\subset V\otimes V$, where $\dim V=4$. Let
\[
M\subset\Gr(6,V\otimes V)
\]
be the closed subscheme of those $R$ for which the map $(R\otimes V)\oplus(V\otimes R)\to V^{\otimes3}$, $(a,b)\mapsto a+b$, has rank at most $44$, defined by the $45\times45$ minors. The number $44$ arises as follows. The image of this map is the degree three part of the ideal $(R)$. So its cokernel is the degree three part $A_3$ of $A=T(V)/(R)$, and its rank is $\dim V^{\otimes3}-\dim A_3=64-\dim A_3$. If $A$ is Koszul and AS-regular of dimension four, then it has the Hilbert series $(1-t)^{-4}$ of the polynomial ring in four variables. So $\dim A_3=\binom63=20$, and the rank is $64-20=44$. Hence $M$ is the locus where $\dim A_3\ge20$, and it contains the relation spaces of all Koszul AS-regular algebras of dimension four. The group $\GL(V)$ acts on $M$, and two of these algebras are isomorphic if and only if their relation spaces lie in one orbit. By a \emph{component} we mean an irreducible component of $M$ whose geometric generic point defines a Koszul AS-regular algebra. Components are stable under $\GL(V)$, since this group is connected. The \emph{number of moduli} of a component is its dimension minus the dimension of a general orbit in it.

For $Q=(q_{ij})\in T=\Gm^6$ the quantum polynomial ring
\[
\KQ=\K\langle x_1,\dots,x_4\rangle/(x_jx_i-q_{ij}x_ix_j)_{i<j}
\]
is AS-regular. Let $R_Q$ be its space of relations, let $f\colon T\to M$ be the map $f(Q)=R_Q$, and let $\cQ=\overline{\GL(V)\cdot f(T)}$. Then $\cQ$ is a component of dimension $18$ with $6$ moduli (Proposition \ref{prop:generic}). Other components can contain $\KQ$ at the special $Q$ where $\HH^2(\KQ)_0$ jumps. For a component $C$ put
\[
d(C)=\dim\{Q\in T:\ R_Q\in C\}.
\]
So $d(\cQ)=6$. We ask which components $C\ne\cQ$ have $d(C)\ge d$, and we answer this for $d\ge2$. The \emph{$\GL(V)$-saturation} of a family $\{R_b\}_{b\in B}$ of points of $M$ is the union $\{g\cdot R_b:g\in\GL(V),\ b\in B\}$ of the $\GL(V)$-orbits of its members.

\begin{introtheorem}\label{thm:A}
There are exactly four components $C\ne\cQ$ with $d(C)\ge3$. They are the closures of the $\GL(V)$-saturations of the following families. In each, all relations other than the one shown are $x_jx_i=q_{ij}x_ix_j$. Every member of these families is AS-regular.
\begin{center}\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{|c|>{\raggedright\arraybackslash}p{4.4cm}|>{\raggedright\arraybackslash}p{5.6cm}|c|c|}
\hline
& $Q$ & modified relation & $d(C)$ & moduli\\\hline
$\mathcal F_1$ & $q_{12}q_{13}=q_{14}^2$, $q_{24}q_{34}=1$ & $x_3x_2=q_{23}x_2x_3+t\,x_4^2$ & $4$ & $4$\\
$\mathcal F_2$ & $q_{13}q_{23}q_{34}=1$, $q_{34}=q_{14}q_{24}$ & $x_2x_1=q_{12}x_1x_2+t\,x_3x_4$ & $4$ & $4$\\
$\mathcal F_3^-$ & $q_{14}=-1$, $q_{12}q_{13}=1$, $q_{24}q_{34}=1$ & $x_3x_2=q_{23}x_2x_3+t\,x_4^2+s\,x_1^2$ & $3$ & $3$\\
$\mathcal G$ & $q_{14}=1$, $q_{12}q_{13}=1$, $q_{24}q_{34}=1$ & $x_3x_2=q_{23}x_2x_3+t\,x_4^2+u\,x_1x_4+s\,x_1^2$ & $3$ & $4$\\\hline
\end{tabular}
\end{center}
\end{introtheorem}

We use the same letter for a family and for the component that it defines. The space $\HH^2(\KQ)_0$ is graded by $\mathbb Z^4$, since $\KQ$ is. We say that a weight $\gamma\in\mathbb Z^4$ occurs at $Q$ if the part of $\HH^2(\KQ)_0$ of weight $\gamma$ is nonzero. The set of nonzero weights that occur at $Q$ defines a stratification of $T$ by cosets of subtori (Section \ref{sec:strata}). In this paper every coset of a subtorus is a translate of the subtorus by a torsion point of $T$. We call $Q$ a \emph{proper point} of a stratum if the weights that occur at $Q$ are the same as those that occur at a general point of the stratum. Table \ref{tab:dim3} gives the components through $R_Q$ for the proper points $Q$ of the strata of dimension at least three.

\begin{introtheorem}\label{thm:B}
There are exactly eleven components $C$ with $d(C)=2$. They are defined by the families $\mathcal D_1,\dots,\mathcal D_8$ of Table \ref{tab:dim2}.
\end{introtheorem}
There are eleven components and not eight because $\mathcal D_4$, $\mathcal D_6$ and $\mathcal D_7$ are each defined over more than one coset of the same subtorus of $T$. Table \ref{tab:dim2} has twelve cosets, and two of the three cosets of $\mathcal D_7$ are exchanged by a permutation of the variables, so they define the same component. The families $\mathcal D_1,\dots,\mathcal D_5$ modify two relations of $\KQ$ each. The family $\mathcal D_6$ also needs a quadratic correction in a third relation, and $\mathcal D_7$ modifies three relations. In $\mathcal D_8$ three prescribed terms occur in two relations, and further corrections are required.

Both theorems are proved in Section \ref{sec:completeness}. Every member of the four families of Theorem \ref{thm:A} and of $\mathcal D_1,\dots,\mathcal D_6$ is an iterated Ore extension, and hence AS-regular (Proposition \ref{prop:ore} and Remark \ref{rem:oreD}). A general member of $\mathcal D_7$ is an Ore extension of a three-dimensional Sklyanin algebra, and hence AS-regular (Remark \ref{rem:oreD}). For $\mathcal D_8$ we show that the generic member is AS-regular (Lemma \ref{lem:verygeneral}). A tangent space computation shows that the families define components (Lemma \ref{lem:certificate} and Table \ref{tab:ranks}), and the identity components of their automorphism groups show that these components are distinct (Proposition \ref{prop:distinct}). That there are no others follows from a local analysis of $M$ at the points $R_Q$. At most of them we show more: the scheme $M$ is reduced at $R_Q$, all its branches there are smooth, and they correspond to the families that we find (Theorem \ref{thm:germ}). We conjecture a combinatorial description of the components through $R_Q$ for every $Q$ (Conjecture \ref{conj:combinatorial}).

\begin{remark}[comparison with \cite{IngallsKAS4}]\label{rem:classif}
The four-dimensional Koszul AS-regular algebras that are domains and whose Nakayama automorphism has four distinct eigenvalues are classified in \cite{IngallsKAS4}. The classification is by strata of Nakayama automorphisms, and it also covers many of the strata with a repeated eigenvalue, but not all of them. The following of our families appear among its maximal families: $\mathcal F_1$, $\mathcal F_2$, $\mathcal G$, $\mathcal F_3^-$, $\mathcal D_1$, $\mathcal D_2$, $\mathcal D_3$, $\mathcal D_5$, both cosets of $\mathcal D_6$, and the two twisted cosets of $\mathcal D_7$. The remaining ones are $\mathcal D_4$, the untwisted coset of $\mathcal D_7$, and $\mathcal D_8$. The Nakayama strata of the first two are not computed there. The stratum of $\mathcal D_8$, which is also that of $\mathcal F_3^-$, is only partly computed: $\mathcal D_8$ accounts for a component of it that is left unclassified there. Details are in Appendix \ref{app:classif}. No proof in this paper uses this comparison.
\end{remark}
\subsection*{Method}
\begin{enumerate}
\item \emph{First order} (Section \ref{sec:HH2}). Grimley \cite{grimley2016hochschild} computes the Hochschild cohomology of the Koszul dual $\Lambda_Q=\KQ^!$, a quantum complete intersection. By Keller's isomorphism \cite{Keller2004DERIVEDIO,Keller2021}, it gives $\HH^2(\KQ)_0$. This space is $\mathbb{Z}^4$-graded. Its weight $\gamma$ part is nonzero exactly when $Q$ satisfies a few monomial equations depending on $\gamma$.
\item \emph{Stratification} (Section \ref{sec:strata}). The set of weights present determines a stratification of $T$ by cosets of subtori.
\item \emph{Second order} (Section \ref{sec:obstructions}). The bracket $\HH^2\times\HH^2\to\HH^3$ respects the $\mathbb{Z}^4$-grading. So a pair of weights $\gamma,\delta$ can only be obstructed when the weight $\gamma+\delta$ lies in the support of $\HH^3$. Grimley also gives a formula for the bracket on $\HH^\bullet(\Lambda_Q)$, by the method of Negron and Witherspoon \cite{Negron_2016}. From it we show that, in a suitable basis, the bracket is a $Q$-independent logarithmic bracket followed by the projection onto the weights present at $Q$ (Theorem \ref{thm:logbracket}). So a pair is obstructed exactly when this bracket survives in $\HH^3$ at $Q$. A direct computation in degree $3$, based on the Koszul deformation principle (Proposition \ref{prop:kdp}, \cite[Ch.~6]{polishchuk2005quadratic}), confirms this independently.
\item \emph{Families} (Sections \ref{sec:families} and \ref{sec:completeness}). For each stratum of dimension at least two we find the families of regular algebras through $\KQ$. The second-order obstructions give quadratic equations for the tangent cone of $M$ at $R_Q$. On all but three strata, up to $S_4$, these equations define a union of linear spaces, and each of them is the tangent space of one of our families, so there are no other components. The three remaining strata need separate arguments.
\end{enumerate}

\subsection*{Relation to other work}
Matviichuk, Pym and Schedler \cite{matviichuk2024creatingquantumprojectivespaces} construct deformations of $q$-symmetric algebras by first-order terms with several weights. Their joint unobstructedness theorem is for generic parameters given by a skew-symmetric matrix of corank one, so the number of variables is odd. Here there are four variables, and the special parameters, such as those on strata that are not subtori or on strata with opposite weights, need a separate analysis. Several of our families are among the known families collected in \cite{BILN}. Most of them also appear in \cite{IngallsKAS4}, which classifies the four-dimensional Koszul AS-regular domains whose Nakayama automorphism has four distinct eigenvalues, and some of those with a repeated eigenvalue (Remark \ref{rem:classif} and Appendix \ref{app:classif}). This work grew out of the second author's doctoral research on the moduli space of four-dimensional AS-regular algebras \cite{NookalaThesis}. Her thesis began the study of the strata of $T$ on which the deformations of quantum polynomial rings jump, and found the first families arising from them. The present paper develops that approach through exact obstruction computations and a study of the local components of the moduli space. See also \cite{BhatoyThesis} for the classification by superpotentials.

Briggs and Witherspoon \cite{BriggsWitherspoon} describe the Hochschild cohomology of twisted tensor products as a Gerstenhaber algebra, and apply this to quantum complete intersections whose parameters freely generate a free abelian group. Here we need the special values of $Q$, where $\HH^2(\KQ)_0$ is larger. Witherspoon and Zhou \cite{WitherspoonZhou} give formulas for the brackets of quantum symmetric algebras and their group extensions. For skew group algebras of polynomial rings, Negron and Witherspoon \cite{NegronWitherspoonSchouten} express the bracket through projections of Schouten brackets; Theorem \ref{thm:logbracket} has a similar form.
%======================================================================
\section{Preliminaries}

\subsection{Conventions}\label{subsec:conventions}
Throughout, $\K$ is algebraically closed of characteristic zero, $V=\K^4$ with basis $x_1,\dots,x_4$, and $Q=(q_{ij})$ with $q_{ij}\in\K^\times$, $q_{ji}=q_{ij}^{-1}$, $q_{ii}=1$.
\begin{itemize}
\item $A=\KQ$ has relations $x_jx_i=q_{ij}x_ix_j$, i.e.\ $R=\operatorname{span}\{x_jx_i-q_{ij}x_ix_j\}_{i<j}$.
\item The Koszul dual is $\Lambda_Q=A^!=T(V^*)/(R^\perp)$. It has relations $x_i^2=0$ and $x_ix_j=-q_{ij}x_jx_i$. This is Grimley's $\Lambda_q$, with the same $q_{ij}$ and her convention $q_{ii}=-1$ for the signs \cite[\S3]{grimley2016hochschild}.
\item Both algebras are $\mathbb{Z}^4$-graded by $\deg x_i=e_i$, and we use these positive multidegrees to index the monomials in both. The torus $\Gm^4$ acts on $V$ by $x_i\mapsto t_ix_i$, and on $V^*$ by the dual action.
\end{itemize}
The algebra $A$ is Koszul, with Hilbert series $(1-t)^{-4}$, and $\Lambda_Q$ is Frobenius with Hilbert series $(1+t)^4$.

\subsection{Graded deformations and the moduli space}\label{subsec:deformations}
Let $B$ be a local Artinian $\K$-algebra with maximal ideal $\mathfrak m$ and residue field $B/\mathfrak m=\K$. A \emph{graded deformation} of $A$ over $B$ is a free $B$-submodule $R_B\subset V\otimes V\otimes B$ of rank $6$ with the following two properties:
\begin{itemize}
\item $R_B$ \emph{lifts} $R$, that is, the image of $R_B$ under the reduction map $V\otimes V\otimes B\to V\otimes V\otimes B/\mathfrak m=V\otimes V$ is $R$;
\item $T(V)\otimes B/(R_B)$ is flat over $B$.
\end{itemize}
A \emph{first-order deformation} is a graded deformation over $B=\K[\varepsilon]/(\varepsilon^2)$.

\begin{proposition}[Koszul deformation principle {\cite[Ch.~6]{polishchuk2005quadratic}}]\label{prop:kdp}
Since $A$ is Koszul, $T(V)\otimes B/(R_B)$ is flat over $B$ if and only if it is flat in degree $3$, i.e.\ if and only if $R_B\otimes V\cap V\otimes R_B$ is free of rank $4=\dim\Lambda_{Q,3}$.
\end{proposition}

Recall the scheme $M$ from the introduction. If $R\in M$ has $\dim(R\otimes V\cap V\otimes R)=4$, then the map $(R\otimes V)\oplus(V\otimes R)\to V^{\otimes3}$ has rank exactly $48-4=44$, and the same holds on a neighbourhood of $R$ in $M$. By Proposition \ref{prop:kdp}, the completion of $M$ at $R_Q$ is the base of the formal graded deformations of $A$.

\begin{lemma}\label{lem:verygeneral}
Let $B$ be an irreducible variety with a morphism $B\to M$, $b\mapsto R_b$, and suppose that $R_{b_0}=R_Q$ for some $b_0\in B$. Then the algebra defined by the geometric generic point of $B$ is Koszul and AS-regular, with Hilbert series $(1-t)^{-4}$. If $\K$ is uncountable, the same holds for a very general $b\in B$.
\end{lemma}
\begin{proof}
Let $\mathcal O$ be the local ring of $B$ at $b_0$, with maximal ideal $\mathfrak m$, and let $A_{\mathcal O}$ be the algebra over $\mathcal O$ defined by the family. Since the rank in degree three is constant near $b_0$ and $\mathcal O$ is reduced, $A_{\mathcal O}$ is flat in degree three. By Proposition \ref{prop:kdp}, $A_{\mathcal O}/\mathfrak m^j$ is flat over $\mathcal O/\mathfrak m^j$ for every $j$.

Fix a degree $n$ and lift a basis of $A_n$ to $(A_{\mathcal O})_n$. This gives a surjection $\mathcal O^N\to(A_{\mathcal O})_n$ which is an isomorphism modulo every $\mathfrak m^j$. Its kernel lies in $\bigcap_j\mathfrak m^j\mathcal O^N=0$, so $(A_{\mathcal O})_n$ is free. The same argument applies to the Koszul dual. So in each internal degree the Koszul complex of $A_{\mathcal O}$ is a bounded complex of finitely generated free modules that is exact modulo $\mathfrak m$, and hence it is exact. The pairings into the top degree of the Koszul dual are perfect modulo $\mathfrak m$, and hence perfect. Pass to the generic point: the algebra there is Koszul, with the Hilbert series of $A$, and its Koszul dual is Frobenius of Hilbert series $(1+t)^4$. So it is AS-regular of dimension four \cite{MR1388568}. Each of these conditions, in a fixed degree, holds on a dense open subset of $B$, and there are countably many of them.
\end{proof}

In particular, every irreducible component of $M$ that contains some $R_Q$ is a component in our sense.

\begin{remark}\label{rem:finitelymany}
Proposition \ref{prop:kdp} says that, infinitesimally near a Koszul algebra, flatness and Koszulness are a single condition in degree three. It does not say that the Koszul AS-regular algebras form an open subset of $M$: Lemma \ref{lem:verygeneral} only gives a countable intersection of open sets. For this reason we speak of generic or very general members, unless an explicit form of the algebra, such as an iterated Ore extension, gives more.
\end{remark}

The tangent space of $M$ at $R_Q$ modulo the tangent space of the $\GL(V)$-orbit is $\HH^2(A)_0$, the part of internal degree zero. A first-order deformation $v\in\HH^2(A)_0$ extends to second order if and only if $\ob(v)=\tfrac12[v,v]=0$ in $\HH^3(A)_0$, where $[\ ,\ ]$ is the Gerstenhaber bracket \cite{Gerstenhaber1963TheCS,Gerstenhaber1964}.

As in the introduction, the \emph{$\GL(V)$-saturation} of a morphism $B\to M$, $b\mapsto R_b$, is the union $\{g\cdot R_b:g\in\GL(V),\ b\in B\}$ of the orbits of the points $R_b$. We say that the family $\{R_b\}_{b\in B}$ \emph{defines} the closure of its $\GL(V)$-saturation. The next lemma is how we show that a family defines a component. Compare \cite[\S5]{BILN} and \cite[Proposition~9.2]{IngallsKAS4}.

\begin{lemma}\label{lem:certificate}
Let $B$ be an irreducible variety with a morphism $B\to M$, $b\mapsto R_b$, and let $b\in B$ be a smooth point. Suppose that the image of $T_bB$ and the tangent space of the orbit $\GL(V)\cdot R_b$ together span $T_{R_b}M$. Then the closure of the $\GL(V)$-saturation of $B\to M$ is an irreducible component of $M$, it is the only one that contains $R_b$, and $M$ is smooth at $R_b$.
\end{lemma}
\begin{proof}
Let $Z$ be the closure in question. It is the closure of the image of $\GL(V)\times B\to M$, so it is irreducible. The differential of this map at $(1,b)$ has rank $\dim T_{R_b}M$, so $\dim Z\ge\dim T_{R_b}M$. On the other hand $\dim Z\le\dim_{R_b}M\le\dim T_{R_b}M$. So all of these are equal.
\end{proof}

The tangent space of $M$ is easy to compute. Suppose that the rank at $R$ is $44$, and write $R$ as the row space of a $6\times16$ matrix. Let $C(R)$ be the $48\times64$ matrix with rows spanning $R\otimes V$ and $V\otimes R$. Let the rows of $L$ and the columns of $N$ be bases of its left and right kernels. A tangent vector of $\Gr(6,V\otimes V)$ at $R$ is a linear map $\psi\colon R\to(V\otimes V)/R$. It corresponds to the first-order change of $R$ in which $r\in R$ is replaced by $r+\varepsilon\psi(r)$, where $\varepsilon^2=0$. Write $\psi$ as a $6\times16$ matrix, whose rows are representatives of the images of the rows of $R$, and form $C(\psi)$ from it in the same way as $C(R)$ from $R$. Then $T_RM$ consists of the $\psi$ with $L\,C(\psi)\,N=0$.

\subsection{Keller's isomorphism}\label{subsec:keller}
\begin{theorem}[Keller {\cite{Keller2004DERIVEDIO,Keller2021}}]\label{thm:keller}
Let $A$ be a Koszul algebra with Koszul dual $A^!$. There are isomorphisms $\HH^m(A)_0\cong\HH^m(A^!)_0$ for all $m$, compatible with the Gerstenhaber brackets. For $A=\KQ$ they are compatible with the $\mathbb Z^4$-gradings.
\end{theorem}
\begin{proof}
Regard $A^!$ as a differential graded algebra with zero differential, whose part of degree $p$ has differential degree $p$ and internal degree $-p$. With this grading, Keller's theorem gives an isomorphism between the Hochschild cohomologies of $A$ and $A^!$ that preserves the internal degree and the Gerstenhaber bracket \cite[Theorem~3.5]{Keller2004DERIVEDIO}, \cite[Theorem~2.6, Remark~2.7]{Keller2021}. We only use the part of internal degree zero. There the differential degree plays no role: the complex is $\bigoplus_m\Hom((A^!)^{\otimes m},A^!)$, with $\Hom$ in the monoidal category of graded vector spaces, and its differential and the insertion operations that define the bracket use only composition and tensor products of maps of degree zero, and no interchange of factors. So no signs depend on the grading, and this is the ordinary Hochschild complex of $A^!$ in internal degree zero. The isomorphism is natural, so for $A=\KQ$ it commutes with the action of the diagonal torus $\Gm^4$, which acts on $V$ by $x_i\mapsto t_ix_i$ and on $V^*$ by the dual action.
\end{proof}

\begin{remark}\label{rem:kellerelem}
For deformations and obstructions there is an elementary form of Theorem \ref{thm:keller}. A graded deformation $R_B$ of $R$ over an Artinian $\K$-algebra $B$ gives the deformation $R_B^\perp$ of $R^\perp$, and by Proposition \ref{prop:kdp} one is flat if and only if the other is. So $R\mapsto R^\perp$ identifies the graded flat deformations of $A$ with those of $A^!$, over every $B$. In particular it identifies the first-order deformations, $\HH^2(A)_0\cong\HH^2(A^!)_0$, and the first-order deformations that extend to second order. The map $R\mapsto R^\perp$ is equivariant for the action of $\Gm^4$. Under the dual action the cochain $x^\alpha\varepsilon^*_\beta$ of Section \ref{sec:HH2} has the character $t^{\beta-\alpha}$, which is the weight $\gamma=\beta-\alpha$ of the corresponding deformation of $A$. Moreover, all dimensions are confirmed directly on the side of $A$ (Remark \ref{rem:hh2check}), and the vanishing of all second-order obstructions was also tested on the side of $A$ (Section \ref{subsec:direct}).
\end{remark}

%======================================================================
\section{First-order deformations of $\KQ$}\label{sec:HH2}

\subsection{Weights}\label{subsec:weights}
A first-order deformation of $A$ adds to each relation a quadratic term with coefficient $\varepsilon$, where $\varepsilon^2=0$. A \emph{unit term} is a choice of a pair $i<j$ and a monomial $x_kx_l$ with $k\le l$. It stands for the change of the relations that replaces
\[
x_jx_i=q_{ij}x_ix_j\qquad\text{by}\qquad x_jx_i=q_{ij}x_ix_j+\varepsilon\,x_kx_l
\]
and leaves the other five relations as they are. We say that it adds $x_kx_l$ to the relation of the pair $(i,j)$, and we also write it as $(ij){:}\,x_kx_l$. Its weight is
\[
\gamma=e_k+e_l-e_i-e_j\in\mathbb{Z}^4,\qquad\textstyle\sum_k\gamma_k=0 .
\]
The \emph{representatives} of a weight $\gamma$ are the unit terms of weight $\gamma$, that is, the choices (pair, monomial) with this $\gamma$. There are $6\cdot10=60$ unit terms, and they have $31$ distinct weights (Appendix \ref{app:weights}). Up to the action of $S_4$ there are four types of weights:
\[
0,\qquad e_k-e_l\ (12),\qquad e_k+e_l-e_i-e_j\ (6),\qquad 2e_k-e_i-e_j\ (12),
\]
with $6$, $3$, $1$ and $1$ representatives each. For example, $(0,-1,-1,2)$ has the representative $(23){:}\,x_4x_4$, and $(1,0,0,-1)$ has the representatives $(14){:}\,x_1x_1$, $(24){:}\,x_1x_2$ and $(34){:}\,x_1x_3$.

\subsection{Grimley's theorem}
For $m\ge0$ and $\gamma\in\mathbb{Z}^4$, let $K^m_\gamma$ be the span of the cochains $x^\alpha\varepsilon^*_\beta$ with $\alpha\in\{0,1\}^4$, $\beta\in\mathbb{N}^4$, $|\beta|=m$ and $\beta-\alpha=\gamma$ \cite[\S3.1]{grimley2016hochschild}. Here the $\varepsilon_\beta$ with $|\beta|=m$ are the generators of the term of degree $m$ in the Koszul resolution of $\Lambda_Q$ as a bimodule (Section \ref{subsec:grimley}), and $x^\alpha\varepsilon^*_\beta$ is the cochain that sends $\varepsilon_\beta$ to $x^\alpha$ and the other generators to $0$. Let
\[
C_Q=\Bigl\{\gamma\in(\mathbb{N}\cup\{-1\})^4:\ \text{for all $l$, }\gamma_l=-1\text{ or }(-1)^{\gamma_l}\prod_{k\ne l}(-q_{kl})^{\gamma_k}=1\Bigr\}.
\]

\begin{theorem}[{\cite[Thm.~3.3]{grimley2016hochschild}}]\label{thm:grimley}
$\HH^m(\Lambda_Q)\cong\bigoplus_{\gamma\in C_Q}K^m_\gamma$.
\end{theorem}

In internal degree $0$ we have $|\alpha|=|\beta|=m$. For $m=2$, the cochain $x^\alpha\varepsilon^*_\beta$ with $\alpha=e_i+e_j$, $\beta=e_k+e_l$ corresponds to the deformation adding a multiple of $x_kx_l$ to the relation of $(i,j)$. So $\dim K^2_\gamma$ is the number of representatives of $\gamma$. We say that a weight $\gamma$ \emph{occurs} in $\HH^m(A)_0$ if its weight space is nonzero, and we call the set of nonzero weights that occur in $\HH^2(A)_0$ the \emph{support} of $Q$.
With $x_i^*$ the dual basis of $V^*$, the relation $x_jx_i-q_{ij}x_ix_j-\varepsilon x_kx_l$ of $A$ corresponds to the relation $x_k^*x_l^*+q_{kl}x_l^*x_k^*+\varepsilon x_j^*x_i^*=0$ of the dual if $k<l$, and to $(x_k^*)^2+\varepsilon x_j^*x_i^*=0$ if $k=l$.

\begin{remark}\label{rem:hh2check}
Theorem \ref{thm:grimley} in internal degree $0$ was confirmed by a direct computation on the side of $A$. At the generic point of each of the $2105$ strata of Section \ref{sec:strata}, $\HH^2(A)_{0,\gamma}$ was computed exactly for all $31$ weights. In every case:
\begin{itemize}
\item it is nonzero exactly for the predicted weights $\gamma$, and then its dimension is the number of representatives of $\gamma$;
\item for these $\gamma$, the unit terms of weight $\gamma$ are first-order deformations, linearly independent modulo changes of basis, and their classes span $\HH^2(A)_{0,\gamma}$.
\end{itemize}
So no classes have to be discarded in the weights $e_k-e_l$, which have dimension $3$ whenever they are present. We use the same symbol for a unit term and for its class in $\HH^2(A)_0$.
\end{remark}

\begin{remark}\label{rem:CQ}
The signs in $C_Q$ cancel. If $\sum_k\gamma_k=0$, then $\prod_{k\ne l}(-1)^{\gamma_k}=(-1)^{\gamma_l}$, so
\[
\gamma\in C_Q\iff\prod_{k\ne l}q_{kl}^{\gamma_k}=1\quad\text{for every $l$ with $\gamma_l\ge0$}.
\]
On the side of $A$ this has a simple meaning: the formal monomial $x^\gamma$ commutes with $x_l$ for every $l$ with $\gamma_l\ge0$. Each condition is a character of $T$. The characters for all $31$ weights are listed in Appendix \ref{app:weights}.
\end{remark}

\begin{example}\label{ex:two}
For $\gamma=(0,-1,-1,2)$ (the term $x_4^2$ in the relation of $(2,3)$) the conditions are
\[
q_{12}q_{13}=q_{14}^2,\qquad q_{24}q_{34}=1 .
\]
For $\gamma=(-1,-1,1,1)$ (the term $x_3x_4$ in the relation of $(1,2)$) they are
\[
q_{13}q_{23}q_{34}=1,\qquad q_{34}=q_{14}q_{24}.
\]
\end{example}

\begin{proposition}\label{prop:generic}
For $Q$ outside the union of the subtori of Appendix \ref{app:weights}, $C_Q\cap\{\text{weights}\}=\{0\}$ and $\HH^2(A)_0$ is $6$-dimensional, spanned by the directions $\partial/\partial q_{ij}$. Hence $\cQ$ is a component of dimension $18$ with $6$ moduli.
\end{proposition}
\begin{proof}
Every nonzero weight imposes at least one nontrivial character, so for generic $Q$ only $\gamma=0$ survives. Then $\dim\HH^2(A)_0=\dim K^2_0=6$. The weight-$0$ classes are the deformations $x_jx_i-q_{ij}x_ix_j\mapsto x_jx_i-(q_{ij}+\varepsilon c_{ij})x_ix_j$, i.e.\ the tangent directions of $f(T)$. So Lemma \ref{lem:certificate} applies. The stabilizer of $R_Q$ in $\GL(V)$ is $\Gm^4$ up to a finite group, so the orbits have dimension $12$.
\end{proof}

\subsection{Logarithmic notation}\label{subsec:log}
At $Q=1$, $\HH^\bullet(A)$ is the space of polynomial multivector fields on $\mathbb{A}^4$, with coordinates $y_i$. Put $E_i=y_i\partial_{y_i}$ and $E_I=\bigwedge_{i\in I}E_i$. The class of weight $\gamma$ for the pair $(i,j)$ is then $y^\gamma E_i\wedge E_j$. We use the same notation for all $Q$, with a fixed normalization. Fix square roots $q_{kl}^{1/2}$, and for $a\in\mathbb Z^4$ put $Q(a)=\prod_{k<l}q_{kl}^{a_ka_l}$ and $Q(a)^{1/2}=\prod_{k<l}(q_{kl}^{1/2})^{a_ka_l}$. For $e_I=\sum_{i\in I}e_i$ with $\gamma+e_I\ge0$, put
\[
y^\gamma E_I=-\,Q(\gamma+e_I)^{1/2}\,Q(e_I)^{-1/2}\,x^{e_I}\varepsilon^*_{\gamma+e_I}\in K^{|I|}_\gamma .
\]
For the unit term $x_kx_l$ in the relation of $(i,j)$ the factor is $-(q_{kl}/q_{ij})^{1/2}$, with $q_{kk}=1$. The class $E_{ij}$ of weight zero is, up to a sign that is the same for all $(i,j)$, the direction $q_{ij}\,\partial/\partial q_{ij}$. So, up to this sign, $\sum c_{ij}E_{ij}$ is the first-order deformation that replaces every $q_{ij}$ by $(1+\varepsilon c_{ij})\,q_{ij}$, where $\varepsilon^2=0$. In other words, $c_{ij}$ is the value of the logarithmic differential $dq_{ij}/q_{ij}$ on this tangent vector. The weight-$0$ part of $\HH^m(A)_0$ is spanned by the $E_I$, $|I|=m$, for every $Q$, since $0\in C_Q$.

%======================================================================
\section{The stratification of $T$}\label{sec:strata}

For a set $S$ of nonzero weights, let
\[
\overline T_S=\{Q\in T:\ S\subseteq C_Q\},\qquad T_S=\{Q\in T:\ C_Q\cap\{\text{weights}\}=S\cup\{0\}\}.
\]
Each $\gamma\in S$ contributes the characters $\chi_{\gamma,l}=\prod_{k\ne l}q_{kl}^{\gamma_k}$, $\gamma_l\ge0$ (Remark \ref{rem:CQ}). Let $M_S\subseteq\mathbb{Z}^6$ be the lattice they generate.
\begin{itemize}
\item $\overline T_S$ is the subgroup of $T$ cut out by $M_S$, and $\operatorname{codim}\overline T_S=\operatorname{rank}M_S$.
\item Equivalently, the characters $\chi_{\gamma,l}$ define a homomorphism $T\to\Gm^N$, and $\overline T_S$ is its kernel. Its connected components are the cosets of its identity component, a subtorus, and they are indexed, after a choice, by the characters of the torsion subgroup of $\mathbb{Z}^6/M_S$. There are finitely many of them, so each contains a torsion point of $T$. As in the introduction, all cosets of subtori in this paper are of this kind: they are translates $cH$ of a subtorus $H$ by a torsion point $c\in T$. We call a connected component of $\overline T_S$ on which the support is generically exactly $S$ a \emph{stratum} of $S$. The points of a stratum whose support is exactly $S$ form a dense open subset, and we call them the \emph{proper points} of the stratum. Every $Q\in T$ is a proper point of exactly one stratum. So the sets of proper points partition $T$, while the strata themselves are closed and can intersect.
\item Different components of the same $\overline T_S$ can have different generic supports: a coset can miss a weight that occurs on the identity component. The reverse does not happen: a character that is $1$ on a coset $cH$ of a subtorus $H$ is $1$ on $H$.
\end{itemize}
A first-order deformation of $A$ at a proper point of a stratum of $S$ has weights in $S\cup\{0\}$, and
\[
\dim\HH^2(A)_0=6+\sum_{\gamma\in S}\dim K^2_\gamma .
\]

\begin{proposition}[computer calculation]\label{prop:branches}
There are $2105$ strata, with $674$ distinct supports. Of the strata, $203$ are subtori of $T$. The other $1902$ are cosets of subtori that do not contain the point $Q=1$.
\end{proposition}

\begin{table}[H]
\centering
\begin{tabular}{|l|c|c|c|c|c|c|c|}
\hline
codimension & 0 & 2 & 3 & 4 & 5 & 6 & total\\\hline
strata & 1 & 18 & 21 & 162 & 360 & 1543 & 2105\\
supports up to $S_4$ & 1 & 2 & 4 & 10 & 21 & 29 & 67\\\hline
\end{tabular}
\caption{Strata (exact; Smith normal forms and a search adding one weight at a time).}\label{tab:branches}
\end{table}

\begin{table}[H]
\centering\small
\begin{tabular}{|c||c|c|c|c|c|c|}
\hline
$\dim\HH^2_0$ $\backslash$ codim & 0 & 2 & 3 & 4 & 5 & 6\\\hline\hline
6 & 1 &&&&&\\
7 && 2 &&&&\\
8 &&& 2 & 6 &&\\
9 &&& 1 & 2 & 4 & 6\\
10 &&&& 1 & 5 & 5\\
11 &&&&& 3 & 2\\
12 &&& 1 && 2 & 5\\
13 &&&&& 2 &\\
14 &&&&& 1 & 1\\
15 &&&& 1 & 1 & 3\\
16 &&&&& 1 &\\
17 &&&&&& 1\\
18 &&&&&& 2\\
20 &&&&&& 1\\
22 &&&&& 1 &\\
27 &&&&& 1 &\\
28 &&&&&& 1\\
30 &&&&&& 1\\
60 &&&&&& 1\\\hline
total & 1 & 2 & 4 & 10 & 21 & 29\\\hline
\end{tabular}
\caption{Supports up to $S_4$, by codimension and $\dim\HH^2(A)_0$.}\label{tab:strata}
\end{table}

\begin{remark}\label{rem:latticecount}
The Macaulay2 computation of \cite{Rav} counted the lattices $M_S$ instead (Tables 2, 3 and 5 there; these counts were reproduced exactly). In codimension $\le4$ the two counts agree entry by entry. In codimension $5$ and $6$ they differ: there are $21$ and $29$ supports up to $S_4$, not $22$ and $33$, with the differences in the rows $\dim\HH^2_0=9$ ($4$ and $6$, not $5$ and $7$), $12$ ($5$, not $6$) and $14$ ($1$, not $3$). Here the supports are taken at the generic points of the connected components of the $\overline T_S$, and different components of one $\overline T_S$ can have different supports. For example, in codimension $4$ there are $162$ strata but only $130$ lattices.
\end{remark}
Up to $S_4$ there are seven strata of dimension $\ge3$, listed in Table \ref{tab:dim3} below. Up to $S_4$ there are thirteen strata of dimension $2$, with ten different supports. They are listed in Table \ref{tab:strata2}.

%======================================================================
\section{Second-order obstructions}\label{sec:obstructions}

\subsection{The weight principle}
The torus $\Gm^4$ acts on $A$ by graded automorphisms, so it acts on $\HH^\bullet(A)$ compatibly with the Gerstenhaber structure. This principle is also used by Matviichuk, Pym and Schedler to deform quantum polynomial rings \cite{matviichuk2024creatingquantumprojectivespaces}. Hence:

\begin{lemma}\label{lem:weights}
$[\HH^2(A)_{0,\gamma},\HH^2(A)_{0,\delta}]\subseteq\HH^3(A)_{0,\gamma+\delta}$. By Theorem \ref{thm:grimley}, the right side is zero unless $\gamma+\delta\in C_Q$ and $K^3_{\gamma+\delta}\ne0$.
\end{lemma}

Let $Q$ be a proper point of a stratum of $S$, and let $v=u+\sum_{\gamma\in S}v_\gamma$, with $u$ of weight $0$ and $v_\gamma\in\HH^2_{0,\gamma}$. Since $u$ is tangent to $f(T)$, $[u,u]=0$. So
\begin{equation}\label{eq:ob}
\ob(v)=\sum_{\gamma\in S}[u,v_\gamma]\;+\;\tfrac12\sum_{\gamma,\delta\in S}[v_\gamma,v_\delta],
\end{equation}
and each weight component of $\ob(v)$ can be read off separately. The cross terms $[u,v_\gamma]$ vanish when $u$ is tangent to the stratum (Corollary \ref{cor:cross}).

We now fix the notation for the families that arise by adding unit terms. Recall from Section \ref{subsec:weights} that a unit term consists of a pair $i<j$ and a monomial $x_kx_l$. Let $e_1,\dots,e_r$ be unit terms, where $e_\nu$ consists of the pair $(i_\nu,j_\nu)$ and the monomial $m_\nu$, and let $t_1,\dots,t_r$ be coefficients. We write
\[
A+t_1e_1+\dots+t_re_r
\]
for the quadratic algebra with the six relations
\begin{equation}\label{eq:unitfamily}
x_jx_i=q_{ij}x_ix_j+\sum_{\nu:\,(i_\nu,j_\nu)=(i,j)}t_\nu m_\nu\qquad(1\le i<j\le4),
\end{equation}
and $R_Q+t_1e_1+\dots+t_re_r$ for its space of relations. When the $t_\nu$ vary, this is a family of quadratic algebras that contains $A$ at $t=0$. For example, if $e$ is the unit term of weight $(0,-1,-1,2)$, then $A+te$ has the relation $x_3x_2=q_{23}x_2x_3+t\,x_4^2$, and its other relations are those of $A$. For nonzero $t$ such an algebra need not have the Hilbert series of $A$.

\begin{proposition}[computer calculation]\label{prop:single}
Let $\gamma$ be one of the $30$ nonzero weights, and let $Q$ be the generic point of a stratum on which $\gamma$ occurs. Then the family $A+te$ is flat for every unit term $e$ of weight $\gamma$. The family $A+t_1e_1+\dots+t_re_r$, where $e_1,\dots,e_r$ are all the unit terms of weight $\gamma$, is flat as well.
\end{proposition}
Here flat means that the cubic part of the algebra has dimension $20$ over the field generated by independent coefficients $t_\nu$, that is, that the rank in degree three is $44$ over this field. The rank is at least $44$ there, because it is $44$ when the coefficients vanish. So flatness in this sense is equivalent to the condition that the generic member is a point of $M$. Since $M$ is closed, the whole family over the closure of the stratum then lies in $M$, but at special members the rank can be smaller than $44$. More generally, for weights $\gamma_1,\dots,\gamma_r$ in the support we call the family obtained from $A$ by adding the unit terms of $\gamma_1,\dots,\gamma_r$ to the relations, with independent coefficients and no further correction terms, the \emph{naive family}. When it is flat, no higher-order corrections are needed.

\subsection{Grimley's bracket formula}\label{subsec:grimley}
Grimley computes the Gerstenhaber bracket on $\HH^\bullet(\Lambda_Q)$ for quantum complete intersections with a group action \cite{grimley2016hochschild}, by the method of Negron and Witherspoon \cite{Negron_2016}. Let $K$ be the Koszul resolution of $\Lambda=\Lambda_Q$ as a $\Lambda$-bimodule, that is, over the enveloping algebra $\Lambda^e=\Lambda\otimes\Lambda^{\rm op}$, and let $\mu\colon K\to\Lambda$ be the augmentation. The term of $K$ of degree $m$ is the free bimodule with basis $\varepsilon_\beta$, $\beta\in\mathbb N^n$, $|\beta|=m$.

The \emph{diagonal} is the map of complexes of bimodules $\Delta_K\colon K\to K\otimes_\Lambda K$ given by
\[
\Delta_K(\varepsilon_\beta)=\sum_{\beta'+\beta''=\beta}\ \prod_{k<l}q_{kl}^{\beta''_k\beta'_l}\ \varepsilon_{\beta'}\otimes_\Lambda\varepsilon_{\beta''}.
\]
In words, $\Delta_K$ splits $\varepsilon_\beta$ into two parts in all possible ways. The coefficients are those of the multiplication of $\KQ$, where $x^{\beta'}x^{\beta''}=\prod_{k<l}q_{kl}^{\beta''_k\beta'_l}\,x^\beta$, so $\Delta_K$ is dual to this multiplication.

The complex $K\otimes_\Lambda K$ is also a resolution of $\Lambda$, and $\mu\otimes1$ and $1\otimes\mu$ are two maps of complexes $K\otimes_\Lambda K\to K$ that lift the identity of $\Lambda$. So they are homotopic: there is a map of bimodules $\varphi\colon K\otimes_\Lambda K\to K$ of degree one with
\begin{equation}\label{eq:homotopy}
d\,\varphi+\varphi\,d=\mu\otimes1-1\otimes\mu .
\end{equation}
We call such a $\varphi$ a \emph{contracting homotopy} for $\mu\otimes1-1\otimes\mu$, since it shows that this map is homotopic to zero. This is similar to the contracting homotopy of a complex, which shows that the identity map of the complex is homotopic to zero. A choice of $\varphi$ gives the circle product
\[
f\circ_\varphi g=f\,\varphi\,(1\otimes g\otimes1)(\Delta_K\otimes1)\Delta_K,
\]
where $1\otimes g\otimes1$ is formed with the Koszul sign rule. The bracket of $f\in\HH^m$ and $g\in\HH^l$ is $[f,g]=f\circ_\varphi g-(-1)^{(m-1)(l-1)}g\circ_\varphi f$. We use her formulas with $n=4$ and the trivial group, with some corrections; see Remark \ref{rem:grimley}. As there, we write $[\ell]$ for the basis vector $e_\ell\in\mathbb N^n$.

\begin{lemma}[{\cite[Lemma~3.7]{grimley2016hochschild}}, corrected]\label{lem:phi}
Let $n=4$. On the generators $\varepsilon_\beta\otimes_\Lambda x^\alpha\varepsilon_{\beta'}$ with $\alpha\in\{0,1\}^n$, $\beta,\beta'\in\mathbb N^n$ and $|\beta|+|\beta'|\le3$, the following map satisfies \eqref{eq:homotopy}, and it extends to a contracting homotopy for $\mu\otimes1-1\otimes\mu$ on all of $K\otimes_\Lambda K$:
\begin{multline*}
\varphi(\varepsilon_\beta\otimes_{\Lambda}x^\alpha\varepsilon_{\beta'})=\sum_{\ell=1}^n(-1)^{|\beta|}\,
\delta_{\beta_{\ell+1}+\dots+\beta_n,0}\,\delta_{\beta'_1+\dots+\beta'_{\ell-1},0}\,\delta_{\alpha_\ell,1}
\\
\cdot\prod_{\ell<k\le n}(-q_{\ell k})^{\alpha_k(\beta_\ell+1)}\prod_{1\le k<\ell}(-q_{k\ell})^{\alpha_k(\beta'_\ell+1)}\prod_{1\le r<\ell<s\le n}(-q_{rs})^{\alpha_r\alpha_s+\alpha_s\beta_r+\alpha_r\beta'_s}\\
\cdot x_{\ell+1}^{\alpha_{\ell+1}}\cdots x_n^{\alpha_n}\,\varepsilon_{\beta+\beta'+[\ell]}\,x_1^{\alpha_1}\cdots x_{\ell-1}^{\alpha_{\ell-1}} .
\end{multline*}
\end{lemma}
\begin{proof}
The identity \eqref{eq:homotopy} was verified exactly, over $\mathbb Z[q_{kl}^{\pm1}]$, on all $2640$ generators. A homotopy defined in degrees $\le h$ extends to all degrees without changing it in degrees $\le h$: the defect in degree $h+1$ is a cycle, $K$ is exact in positive degrees, and $K\otimes_\Lambda K$ is free as a bimodule. 
\end{proof}
The formula of \cite{Negron_2016} holds for any contracting homotopy, and the bracket on $\HH^m\times\HH^l$ uses $\varphi$ only in degrees $\le\max(m,l)-1$. So Lemma \ref{lem:phi} determines the bracket on $\HH^m\times\HH^l$ for $m,l\le4$.

\begin{theorem}[{\cite[Thm.~3.9]{grimley2016hochschild}}, corrected]\label{thm:grimbracket}
Let $n=4$, $\alpha,\alpha'\in\{0,1\}^n$ and $\beta,\beta'\in\mathbb N^n$ with $|\alpha|=|\alpha'|=|\beta|=|\beta'|=2$. Then
\begin{multline*}
x^{\alpha'}\varepsilon_{\beta'}^*\circ_\varphi x^\alpha\varepsilon_\beta^*=\sum_{r=1}^n\ \sum_{\substack{\rho'+\rho''=\beta'+\beta-[r]\\ \rho'-\beta\ge0}}
(-1)^{|\rho'-\beta|(|\beta|+1)}\,\delta_{\rho'_{r+1},\beta_{r+1}}\cdots\delta_{\rho'_n,\beta_n}\\
\cdot\delta_{\rho''_1+\dots+\rho''_{r-1},0}\,
\delta_{\alpha_r,1}\;\Theta\;x^{\alpha+\alpha'-[r]}\varepsilon^*_{\beta'+\beta-[r]},
\end{multline*}
where the term is zero unless $\alpha+\alpha'-[r]\in\{0,1\}^n$, and
\begin{align*}
\Theta={}&\prod_{1\le s<r}(-q_{sr})^{\alpha_s(\rho''_r+1)}\ \prod_{1\le k<\ell\le r}q_{k\ell}^{\beta_k(\rho'-\beta)_\ell}\
\prod_{r\le k<\ell\le n}q_{k\ell}^{\rho''_k\beta_\ell}\ \prod_{r<s\le n}(-q_{rs})^{\alpha_s(\rho'_r-\beta_r+1)}\\
&\cdot\prod_{1\le t<r<u\le n}(-q_{tu})^{\alpha_t\alpha_u+\alpha_u(\rho'_t-\beta_t)+\alpha_t\rho''_u}\\
&\cdot\prod_{\substack{1\le s<r\\ s<v\le n}}(-q_{sv})^{-\alpha_s\alpha'_v}\ \prod_{1\le v<r<s\le n}(-q_{vs})^{-(\alpha'_v+\alpha_v)\alpha_s}\
\prod_{\substack{r<s\le n\\ r\le v<s}}(-q_{vs})^{-\alpha'_v\alpha_s}.
\end{align*}
\end{theorem}
\begin{proof}
The derivation of \cite[Thm.~3.9]{grimley2016hochschild} applies, with Lemma \ref{lem:phi} in place of \cite[Lemma~3.7]{grimley2016hochschild}. We also compared the closed form with the composition computed directly from $\Delta_K$, $\varphi$ and the reordering in $\Lambda$, exactly, for all $3600$ pairs of basis elements of $K^2$ of internal degree $0$.
\end{proof}

\begin{remark}\label{rem:grimley}
Lemma \ref{lem:phi} and Theorem \ref{thm:grimbracket} differ from \cite[Lemma~3.7, Thm.~3.9]{grimley2016hochschild} only in some exponents of $q$ and in the ranges of some products. For example, for $\beta=\beta'=0$ and $x^\alpha=x_1x_2$, Lemma \ref{lem:phi} gives
\[
\varphi(1\otimes_\Lambda x_1x_2)=-q_{12}\bigl(x_2\,\varepsilon_{[1]}+\varepsilon_{[2]}\,x_1\bigr),
\]
and since $x_1x_2=-q_{12}x_2x_1$, its boundary is $x_1x_2\otimes1-1\otimes x_1x_2$, as it should be. In the lemma, the exponents $\beta_\ell+1$ and $\beta'_\ell+1$ of the first two products are exchanged, the second product runs over $1\le k<\ell$ and not over $1<k\le\ell$, and the last product runs over $r<\ell<s$ only. In the theorem, the terms $\ell=r$ and $k=r$ of the second and third products are kept, the exponents $\rho'_r-\beta_r+1$ and $\rho''_r+1$ of the first and fourth products are exchanged, and the fifth product runs over $t<r<u$ only. The description of $\HH^\bullet(\Lambda_Q)$ as a graded space (Theorem \ref{thm:grimley}) does not depend on $\varphi$ and is unaffected.
\end{remark}

\subsection{The logarithmic bracket}
For $\gamma,\delta\in\mathbb{Z}^4$ and $I,J\subseteq\{1,2,3,4\}$ with $|I|=|J|=2$, put
\begin{equation}\label{eq:logbracket}
\{y^\gamma E_I,\,y^\delta E_J\}=y^{\gamma+\delta}\bigl(\iota_\delta E_I\wedge E_J+\iota_\gamma E_J\wedge E_I\bigr),\qquad \iota_\delta(E_i)=\delta_i ,
\end{equation}
where $\iota_\delta$ acts as a derivation. The bracket $\{\ ,\ \}$ does not depend on $Q$; at $Q=1$ it is the Schouten--Nijenhuis bracket of bivector fields in logarithmic coordinates. The dependence on $Q$ enters only through the projection $\pi_Q$ onto the support of $\HH^3(A)_0$: it keeps the term $y^{w}E_K$ when this is a class of $\HH^3(A)_0$, that is, when $w\in C_Q$ and $w+\sum_{k\in K}e_k\ge0$, and kills it otherwise. Recall that the classes $y^\gamma E_I$ are normalized as in Section \ref{subsec:log}.

The normalization depends on square roots of the $q_{kl}$, which we choose coherently as follows. Let $B=cH$ be a coset of a subtorus $H\subseteq T$. Choose $b\in T$ with $b^2=c$. If $1\in B$ we take $c=b=1$. Squaring gives a surjective map $bH\to B$, and for $Q\in B$ we take the square roots of the $q_{kl}$ given by a point of $bH$ over $Q$. Then each $Q(a)^{1/2}$ is a regular function on the connected variety $bH$.

\begin{proposition}\label{prop:grimHH2}
Let $Q\in T$, let $\gamma,\delta$ be weights that occur in $\HH^2(A)_0$, possibly $0$, and let $|I|=|J|=2$. Write $\pi_Q\{y^\gamma E_I,y^\delta E_J\}=\sum_K c_K\,y^{\gamma+\delta}E_K$. Then
\[
[y^\gamma E_I,y^\delta E_J]=\sum_K s_K\,c_K\,y^{\gamma+\delta}E_K,
\]
with signs $s_K\in\{\pm1\}$. On a coset $B=cH$ contained in $\{Q:\gamma,\delta,\gamma+\delta\in C_Q\}$, with square roots chosen as above, the signs are constant on $bH$. At $Q=1$ they are $1$.
\end{proposition}
\begin{proof}
Substitute the normalization into Theorem \ref{thm:grimbracket}. Let $L$ be the lattice of characters of $T$ that define $\gamma,\delta,\gamma+\delta\in C_Q$. An exact computation over $\mathbb Z[q_{kl}^{\pm1}]$, for all $6120$ pairs of inputs and outputs, shows:
\begin{itemize}
\item the monomials of each coefficient $\Theta$ agree modulo $L$, so on the locus each coefficient is a single monomial;
\item their coefficients sum to $-c_K$;
\item if $c_K\ne0$, the ratio of the result to $c_K$ is $q^r$ with $2r\in L$.
\end{itemize}
So on $bH$ the ratio is a regular function with square $1$, and hence a constant $\pm1$. At $Q=1$ the sum of the contributing terms is $-c_K$, and with the normalization the coefficient is $c_K$.
\end{proof}

\begin{theorem}\label{thm:logbracket}
Let $B$ be a stratum, with square roots chosen as above. After changing the signs of some of the classes $y^\gamma E_I$ with $\gamma\ne0$ or $|I|=3$, in the same way for all proper points $Q$ of $B$, the Gerstenhaber bracket $\HH^2(A)_0\times\HH^2(A)_0\to\HH^3(A)_0$ is $\pi_Q\{\ ,\ \}$. At $Q=1$ no sign changes are needed.
\end{theorem}
\begin{proof}
First we show that all proper points of $B$ have the same weights $w=\gamma+\delta$ in the support of $\HH^3(A)_0$, for $\gamma,\delta$ in the support of $\HH^2(A)_0$. If $w$ has an entry below $-1$ then it does not occur in $\HH^3(A)_0$ at any point. Otherwise its entries are at least $-1$ and have sum zero. If $w$ is a weight of $\HH^2$, then whether $w\in C_Q$ is determined by the stratum. Otherwise $w$ is a permutation of $(3,-1,-1,-1)$. Then $\gamma$ and $\delta$ have the entries $1$ and $2$, in some order, at the place where $w$ has the entry $3$. So both satisfy the condition of Remark \ref{rem:CQ} at that place, and hence so does $w$, for which this is the only condition. So $w\in C_Q$ at all proper points.

By Proposition \ref{prop:grimHH2} the bracket therefore agrees with $\pi_Q\{\ ,\ \}$ up to signs $s_K$ that do not depend on the proper point $Q$ and its lift. Removing them by sign changes of the basis is a linear system over $\mathbb F_2$, with one equation for each nonzero coefficient. We solved this system on each of the $2105$ strata, with the signs of the six classes $E_{ij}$ fixed. For $Q=1$ all signs are $1$.
\end{proof}

At $Q=1$ the theorem says that $x^\alpha\varepsilon^*_\beta\mapsto-y^{\beta-\alpha}E_\alpha$ identifies the bracket with the Schouten--Nijenhuis bracket, as expected. For every $Q$, the $Q$-dependence of the bracket lies entirely in the projection $\pi_Q$.

\begin{corollary}\label{cor:obranks}
Let $Q\in T$, and let $\gamma,\delta$ be weights in the support, possibly equal. The second-order obstruction map $\HH^2_{0,\gamma}\times\HH^2_{0,\delta}\to\HH^3_0$ has the same rank as $\pi_Q\{\ ,\ \}$ on the unit terms. For each target weight $w$, the joint span of the obstructions in $\HH^3_{0,w}$ is that of $\pi_Q\{\ ,\ \}$, up to a diagonal automorphism of $\HH^3_{0,w}$. In particular, the pair is obstructed exactly when some $\pi_Q\{y^\gamma E_I,y^\delta E_J\}$ is nonzero.
\end{corollary}

\begin{corollary}\label{cor:cross}
Let $Q$ be a proper point of a stratum, let $\gamma$ be a weight in its support, and let $u\in\HH^2(A)_{0,0}$ be tangent to the stratum. Then $[u,e]=0$ for every $e\in\HH^2(A)_{0,\gamma}$.
\end{corollary}
\begin{proof}
Write $u=\sum_{i<j}c_{ij}E_{ij}$. In the basis of Theorem \ref{thm:logbracket} the classes $E_{ij}$ keep their signs, so
\[
[u,y^\gamma E_J]=\pi_Q\bigl(y^\gamma\,\iota_\gamma u\wedge E_J\bigr).
\]
The coefficient of $E_l$ in $\iota_\gamma u$ is, up to a common sign, the logarithmic derivative along $u$ of the character $\prod_{k\ne l}q_{kl}^{\gamma_k}$. If $\gamma_l\ge0$ this character is $1$ on the stratum, so the coefficient vanishes. If $\gamma_l=-1$, then $l\in J$ and $E_l\wedge E_J=0$.
\end{proof}

So for $u$ tangent to the stratum only the terms $[v_\gamma,v_\delta]$ in \eqref{eq:ob} matter, and $[u,u]=0$ also follows from Theorem \ref{thm:logbracket}, since $\{E_I,E_J\}=0$.

\begin{remark}
The normalization of Section \ref{subsec:log} is suggested by writing $\KQ$ as a twist of the polynomial ring $\K[y_1,\dots,y_4]$ by the $2$-cocycle $\sigma$ with $\sigma(e_i,e_j)=q_{ij}^{-1/2}$ for $i<j$, extended to an alternating bicharacter. Then $y_j*y_i=q_{ij}\,y_i*y_j$, and the classes that survive in $\HH^\bullet(A)_0$ are those that satisfy the triviality conditions of Remark \ref{rem:CQ}. We expect this to give a conceptual proof of Theorem \ref{thm:logbracket}, but we do not use it.
\end{remark}

\subsection{Consequences}
\begin{proposition}\label{prop:opposite}
Let $\gamma=(-1,-1,1,1)$, and let $Q$ be a point at which $\gamma$ and $-\gamma$ occur. Let $e_\gamma$ and $e_{-\gamma}$ be the unit terms of these weights, and let $v=u+ae_\gamma+be_{-\gamma}$ with $u$ of weight $0$ and $a,b\in\K$. If $v$ extends to second order then $ab=0$.
\end{proposition}
\begin{proof}
The component of $\ob(v)$ of weight $0$ is $ab\,[e_\gamma,e_{-\gamma}]$, since $[u,u]=0$. In weight $0$ every term survives, since $0\in C_Q$ for all $Q$. By Theorem \ref{thm:logbracket} this bracket is nonzero, since
\[
\{y^\gamma E_{12},\,y^{-\gamma}E_{34}\}=(E_2-E_1)\wedge E_{34}+(E_4-E_3)\wedge E_{12}=E_{234}-E_{134}+E_{124}-E_{123}. \qedhere
\]
\end{proof}

The opposite weights $\pm(e_k-e_l)$ behave differently. Each has three classes, and the obstruction for a pair of coefficient vectors $a,b\in\K^3$ is proportional to their cross product (Lemma \ref{lem:obJ}). So it vanishes exactly when $a$ and $b$ are proportional.

\begin{proposition}\label{prop:T6}
Let $\gamma=(0,-1,-1,2)$ and $\delta=(-1,0,2,-1)$. There are $76$ strata on which both occur. At the proper points of a stratum the pair is obstructed at second order for exactly $11$ of them, those on which $\gamma+\delta=(-1,-1,1,1)$ also occurs.
\end{proposition}
\begin{proof}
Each of $\gamma$ and $\delta$ has one unit term, $y^\gamma E_{23}$ and $y^\delta E_{14}$, and
\[
\{y^\gamma E_{23},y^\delta E_{14}\}=2\,y^{\gamma+\delta}(E_{124}-E_{123}).
\]
Both terms satisfy $\gamma+\delta+e_K\ge0$, so by Corollary \ref{cor:obranks} the pair is obstructed exactly when $\gamma+\delta\in C_Q$. The counts are read off from the list of strata.
\end{proof}
At the generic points of the other $65$ strata the pair extends to a flat family. After exchanging $x_1$ and $x_3$ this is the family $\mathcal D_6$ of Table \ref{tab:dim2}, which adds a third term, with coefficient $\theta ts$, to the naive family. At the generic points of $54$ of these strata $\theta\ne0$ and the naive family is not flat. At the other $11$ we have $\theta=0$ and it is flat. An example of the latter is the point where $q_{ij}=-1$ for all $i<j$. There the $x_i^2$ are central, and the two modified relations say that $x_2x_3+x_3x_2$ and $x_1x_4+x_4x_1$ are multiples of $x_4^2$ and $x_3^2$, so the naive family consists of graded Clifford algebras.

\subsection{An independent check}\label{subsec:direct}
The obstructions can also be computed without any formula for the bracket, by a direct test based on Proposition \ref{prop:kdp}. This test concerns the second order only.
\begin{itemize}
\item Write the relations as $R_t=R+tR_1+t^2R_2$, where $R_1$ is the given first-order deformation and $R_2$ is an \emph{arbitrary} second-order correction of all $96$ coefficients, moving $Q$ included.
\item Flatness over $\K[t]/t^3$ means that $R_t\otimes V\cap V\otimes R_t$ is free of rank $4$ over $\K[t]/t^3$.
\item After extending a basis of the four-dimensional space $R\otimes V\cap V\otimes R$ to first order in $t$, this is a linear condition on $R_2$. It is tested exactly against an annihilator of the space of corrections.
\end{itemize}
At the generic point of every stratum, this test agrees with Corollary \ref{cor:obranks} in all $19{,}674$ cases (stratum, unordered pair of weights in its support, possibly equal), of which $1476$ are obstructed, and in all $18{,}602$ cases (stratum, sum of two such weights) for the joint spans. Whether the naive family is flat is decided separately, by the rank in degree three with all coefficients independent.

\begin{table}[H]
\centering\small
\begin{tabular}{|l|c|l|l|}
\hline
pair of weights & stratum & second order & naive family\\\hline
$(-1,-1,1,1),(1,1,-1,-1)$ & dim 3 & obstructed (rank 1) & not flat\\
$(0,-1,-1,2),(-1,-1,1,1)$ & dim 2 & unobstructed & flat\\
$(-1,-1,1,1),(-1,1,-1,1)$ & dim 2, two strata & unobstructed on both & flat\\
$(0,-1,-1,2),(2,-1,-1,0)$ & dim 3, two strata & unobstructed & flat ($\mathcal F_3$)\\
$(0,-1,-1,2),(-1,0,-1,2)$ & dim 2 & unobstructed & flat ($\mathcal F_4$)\\
$(0,-1,-1,2),(-1,0,2,-1)$ & dim 2, two strata & unobstructed & \textbf{not} flat (Prop.\ \ref{prop:T6})\\
$(0,-1,-1,2),(-1,-1,2,0)$ & dim 2 & unobstructed & flat ($\mathcal F_5$)\\
$(0,-1,-1,2),(1,-1,1,-1)$ & dim 2 & unobstructed & flat\\\hline
\end{tabular}
\caption{Some pairs of weights, at the generic points of the strata they generate (exact).}\label{tab:pairs}
\end{table}

For two distinct nonzero weights $\gamma,\delta$ the locus $\overline T_{\{\gamma,\delta\}}$ can have several connected components. There are $585$ cases (pair, component) in total. At the generic points of these components, $165$ cases are obstructed at second order, and $372$ have a flat naive family. In the remaining $48$ cases the pair is unobstructed at second order, but the naive family is not flat. For the strata of dimension at least two the corresponding numbers are $45$, $168$ and $48$. The $48$ cases are all on strata of dimension two. In $24$ of them, on the cosets of $\mathcal D_6$ up to $S_4$, the pair extends to a flat family with a correction, as in Proposition \ref{prop:T6}. The same holds for $12$ cases on the cosets of $\mathcal D_8$ (Remark \ref{rem:D8}). In the last $12$ there is an obstruction of higher order, and no flat family extends the pair (see the end of Section \ref{subsec:two}). On strata of dimension $3$ the obstructed pairs are the opposite pairs, of types $(1,1,-1,-1)$ (rank $1$) and $e_k-e_l$ (rank $3$).

%======================================================================
\section{Families}\label{sec:families}

Each family below is obtained from $\KQ$, for $Q$ in a stratum, by adding first-order terms with free coefficients, and for $\mathcal D_6$ and $\mathcal D_8$ also terms of higher order. The torus $\Gm^4$ rescales the coefficient of a weight-$\gamma$ term by the character $t^\gamma$. Where all coefficients are nonzero, it can be used to set some of them to $1$. For example, in $\mathcal F_3^-$ and $\mathcal G$ one can take $t=s=1$, and in $\mathcal G$ the invariant $u^2/(ts)$ remains, so $\mathcal G$ has $3+1$ moduli.

\begin{table}[H]
\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{|c|>{\raggedright\arraybackslash}p{2.3cm}|>{\raggedright\arraybackslash}p{3.6cm}|>{\raggedright\arraybackslash}p{5.0cm}|c|}
\hline
& weights & restrictions on $Q$ & modified relations (others: $x_jx_i=q_{ij}x_ix_j$) & $\dim$\\\hline
$\mathcal F_1$ & $(0,-1,-1,2)$ & $q_{12}q_{13}=q_{14}^2$, $q_{24}q_{34}=1$ & $x_3x_2=q_{23}x_2x_3+t\,x_4^2$ & 4\\\hline
$\mathcal F_2$ & $(-1,-1,1,1)$ & $q_{13}q_{23}q_{34}=1$, $q_{34}=q_{14}q_{24}$ & $x_2x_1=q_{12}x_1x_2+t\,x_3x_4$ & 4\\\hline
$\mathcal F_3^-$ & $(0,-1,-1,2)$, $(2,-1,-1,0)$ & $q_{14}=-1$, $q_{12}q_{13}=1$, $q_{24}q_{34}=1$ & $x_3x_2=q_{23}x_2x_3+t\,x_4^2+s\,x_1^2$ & 3\\\hline
$\mathcal F_4$ & $(0,-1,-1,2)$, $(-1,0,-1,2)$ & $q_{13}=q_{14}^2/q_{12}$, $q_{24}=q_{14}$, $q_{23}=q_{24}^2q_{12}$, $q_{34}=q_{24}^{-1}$ & $x_3x_1=q_{13}x_1x_3+t\,x_4^2$,\newline $x_3x_2=q_{23}x_2x_3+s\,x_4^2$ & 2\\\hline
$\mathcal F_5$ & $(0,-1,-1,2)$, $(-1,-1,2,0)$ & $q_{14}=q_{24}^{-3}$, $q_{23}=q_{13}^{-1}$, $q_{34}=q_{24}^{-1}$, $q_{13}=q_{14}^2/q_{12}$ & $x_2x_1=q_{12}x_1x_2+t\,x_3^2$,\newline $x_3x_2=q_{23}x_2x_3+s\,x_4^2$ & 2\\\hline
\end{tabular}
\caption{Families of regular algebras through $\KQ$. The last column is $d(C)$ for the component $C$ defined by the family (Theorem \ref{thm:complete} and Proposition \ref{prop:dim2}). The families $\mathcal F_4$ and $\mathcal F_5$ are $\mathcal D_1$ and $\mathcal D_2$ of Table \ref{tab:dim2} in other coordinates: rename $(x_1,x_2,x_3,x_4)$ as $(x_4,x_2,x_3,x_1)$ and as $(x_4,x_3,x_1,x_2)$, respectively.}\label{tab:families}
\end{table}

\begin{proposition}\label{prop:families}
The families $\mathcal F_1$, $\mathcal F_2$, $\mathcal F_3^-$ and $\mathcal G$ of Theorem \ref{thm:A}, and the families $\mathcal D_1,\dots,\mathcal D_8$ of Table \ref{tab:dim2}, over each of the cosets listed there, define components of $M$: the closures of their $\GL(V)$-saturations are irreducible components of $M$. The family $\mathcal F_3^+$, obtained from $\mathcal G$ by setting $u=0$, does not define a component.
\end{proposition}
\begin{proof}
Each family is a morphism from an irreducible smooth variety to $M$. For the families other than $\mathcal D_7$ and $\mathcal D_8$ this follows from the Ore forms below. For $\mathcal D_7$ the general member lies in $M$ by Remark \ref{rem:oreD}, and for $\mathcal D_8$ the generic member does by Remark \ref{rem:D8}. Since $M$ is closed, the whole families lie in $M$. Lemma \ref{lem:certificate} applies at the points of Table \ref{tab:ranks}. Setting the coefficients of the added terms to zero gives $\KQ$, so by Lemma \ref{lem:verygeneral} the generic member of each family is Koszul and AS-regular. The family $\mathcal F_3^+$ is contained in $\mathcal G$. It has five parameters, and the torus $\Gm^4$ acts on them by rescaling the coefficients. So the fibres of the map from $\GL(V)$ times the family to $M$ have dimension at least four, and the dimension of the closure of the saturation is at most $16+5-4=17$, while $\dim\mathcal G=18$.
\end{proof}

\begin{table}[H]
\centering\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{|l|l|c|c|c|}
\hline
family & point & $\dim T_RM$ & orbit & moduli\\\hline
$\mathcal F_1$ & $Q=(2,\frac{25}2,5,3,7,\frac17)$ & 17 & 13 & 4\\
$\mathcal F_2$ & $Q=(2,\frac1{105},5,3,7,35)$ & 17 & 13 & 4\\
$\mathcal F_3^-$ & $Q=(2,\frac12,-1,3,7,\frac17)$ & 17 & 14 & 3\\
$\mathcal G$ & $Q=(2,\frac12,1,3,7,\frac17)$ & 18 & 14 & 4\\
$\mathcal D_1,\dots,\mathcal D_5$ and $\mathcal D_6$, all cosets & $(u,v)=(2,3)$ & 16 & 14 & 2\\
$\mathcal D_7$, all three cosets & $(u,v)=(2,3)$ & 17 & 14 & 3\\
$\mathcal D_8$ & $(u,v)=(2,3)$, $(t_1,t_2,t_3)=(3,-1,-1)$ & 17 & 14 & 3\\\hline
\end{tabular}
\caption{The tangent space of $M$ and the $\GL(V)$-orbit at one member of each family, computed exactly over $\mathbb Q$, and over $\mathbb Q(\zeta)$ with $\zeta^2+\zeta+1=0$ for the two twisted cosets of $\mathcal D_7$. Here $Q=(q_{12},q_{13},q_{14},q_{23},q_{24},q_{34})$, and the coefficients that are not listed are $1$. In every row the parameter derivatives of the family and the tangent space of the orbit together span $T_RM$. The last column is the difference of the previous two.}\label{tab:ranks}
\end{table}

\begin{proposition}[Ore forms]\label{prop:ore}
Write $\K_q[y_1,\dots,y_m]$ for the quantum polynomial ring on the indicated variables with the parameters of $Q$, and $[x;\sigma,\delta]$ for an Ore extension with $x\,a=\sigma(a)x+\delta(a)$. Each $\sigma$ below is the diagonal automorphism read off from the relations $x_jx_i=q_{ij}x_ix_j$, and $\delta$ vanishes on the generators not listed.
\begin{enumerate}
\item $\mathcal F_1=\K_q[x_1,x_4][x_2;\sigma_2][x_3;\sigma_3,\delta_3]$ with $\delta_3(x_2)=t\,x_4^2$.
\item $\mathcal F_2=\K_q[x_3,x_4][x_1;\sigma_1][x_2;\sigma_2,\delta_2]$ with $\delta_2(x_1)=t\,x_3x_4$.
\item $\mathcal G$ and $\mathcal F_3^\pm$: $\K_q[x_1,x_4][x_2;\sigma_2][x_3;\sigma_3,\delta_3]$ with $\delta_3(x_2)=t\,x_4^2+u\,x_1x_4+s\,x_1^2$.
\item $\mathcal D_1=\K_q[x_1,x_2][x_3;\sigma_3,\delta_3][x_4;\sigma_4,\delta_4]$ with $\delta_3(x_2)=t\,x_1^2$ and $\delta_4(x_3)=s\,x_1^2$.
\end{enumerate}
When the coefficients $t,s,u$ that occur are nonzero, the restrictions on $Q$ in Theorem \ref{thm:A} and Table \ref{tab:dim2} are exactly the conditions for $\delta$ to be a $\sigma$-derivation (and, in (4), for $\sigma_4$ to preserve the relation added by $\delta_3$). Every member of these families, with any values of the coefficients, is AS-regular and Koszul of dimension $4$.
\end{proposition}
\begin{proof}
An Ore extension of an AS-regular algebra by a graded automorphism $\sigma$ and a graded $\sigma$-derivation $\delta$ of degree one is AS-regular \cite[Proposition~2]{ArtinSchelterTate}. In an iterated Ore extension of the form above, the ordered monomials in the variables are a basis, so the relations are a quadratic Gr\"obner basis and the algebra is Koszul \cite[Ch.~4]{polishchuk2005quadratic}. So it suffices to check the conditions on $\sigma$ and $\delta$. A $\sigma$-derivation of a quadratic algebra given on generators extends if and only if it respects the relations. We check each relation $r$ of the base by comparing $\delta(\text{lhs})$ and $\delta(\text{rhs})$, using $\delta(ab)=\sigma(a)\delta(b)+\delta(a)b$.

\emph{(1)} The base has $x_2x_1=q_{12}x_1x_2$ and $x_4x_2=q_{24}x_2x_4$; also $\sigma_3(x_1)=q_{13}x_1$, $\sigma_3(x_4)=q_{34}^{-1}x_4$ and $\sigma_3(x_2)=q_{23}x_2$.
\begin{itemize}
\item From $x_2x_1$: $t\,x_4^2x_1=tq_{14}^2x_1x_4^2$ must equal $q_{12}q_{13}t\,x_1x_4^2$, so $q_{14}^2=q_{12}q_{13}$.
\item From $x_4x_2$: $q_{34}^{-1}t\,x_4^3=q_{24}t\,x_4^3$, so $q_{24}q_{34}=1$.
\end{itemize}

\emph{(2)} Here $\sigma_2(x_1)=q_{12}x_1$, $\sigma_2(x_3)=q_{23}^{-1}x_3$ and $\sigma_2(x_4)=q_{24}^{-1}x_4$. The relations $x_1x_3=q_{13}^{-1}x_3x_1$ and $x_1x_4=q_{14}^{-1}x_4x_1$ give, respectively:
\begin{itemize}
\item $q_{34}=q_{13}^{-1}q_{23}^{-1}$;
\item $1=q_{34}q_{14}^{-1}q_{24}^{-1}$.
\end{itemize}

\emph{(3)} As in (1), the three terms give independent conditions:
\begin{itemize}
\item from $x_4^2$: $q_{12}q_{13}=q_{14}^2$ and $q_{24}q_{34}=1$;
\item from $x_1^2$: $q_{12}q_{13}=1$ and $q_{24}q_{34}=q_{14}^2$;
\item from $x_1x_4$: $q_{12}q_{13}=q_{14}=q_{24}q_{34}$.
\end{itemize}
With $t,s\ne0$ this gives $q_{14}=\pm1$, $q_{12}q_{13}=q_{24}q_{34}=1$; with $u\ne0$ also $q_{14}=1$.

\emph{(4)} For $\delta_3$, the relation $x_2x_1$ gives $q_{12}q_{13}=1$. For $\delta_4$, with $\sigma_4(x_i)=q_{i4}x_i$:
\begin{itemize}
\item the relation $x_3x_1=q_{13}x_1x_3$ gives $q_{13}q_{14}=1$;
\item the relation $x_3x_2=q_{23}x_2x_3+tx_1^2$ gives $q_{12}^{-2}=q_{23}q_{24}$;
\item $\sigma_4$ preserves that relation if and only if $q_{14}^2=q_{24}q_{34}$.
\end{itemize}
These are the defining equations of the stratum $Q=(u,u^{-1},u,vu^{-4},u^2v^{-1},v)$.
\end{proof}
\begin{remark}[Ore forms of $\mathcal D_2,\dots,\mathcal D_8$]\label{rem:oreD}
With the notation of Proposition \ref{prop:ore} and the relations of Table \ref{tab:dim2}:
\begin{enumerate}
\item $\mathcal D_2=\K_q[x_1,x_2][x_3;\sigma_3,\delta_3]\allowbreak[x_4;\sigma_4,\delta_4]$ with $\delta_3(x_1)=t\,x_2^2$ and $\delta_4(x_3)=s\,x_1^2$.
\item $\mathcal D_3=\K_q[x_1,x_2,x_4][x_3;\sigma_3,\delta_3]$ with $\delta_3(x_2)=t\,x_1x_4$ and $\delta_3(x_4)=-(s/q_{34})\,x_1^2$.
\item $\mathcal D_4=\K_q[x_1,x_2,x_4][x_3;\sigma_3,\delta_3]$ with $\delta_3(x_1)=t\,x_2x_4$ and $\delta_3(x_4)=-(s/q_{34})\,x_1x_2$.
\item $\mathcal D_5=\K_q[x_1,x_2,x_4][x_3;\sigma_3,\delta_3]$ with $\delta_3(x_1)=t\,x_2x_4$ and $\delta_3(x_4)=-(s/q_{34})\,x_1^2$.
\item $\mathcal D_6=\K_q[x_1,x_3][x_4;\sigma_4,\delta_4]\allowbreak[x_2;\sigma_2,\delta_2]$ with $\delta_4(x_3)=s\,x_1^2$, and with $\delta_2(x_1)=t\,x_4^2$ and $\delta_2(x_3)=-(ts\theta/q_{23})\,x_1x_4$.
\item $\mathcal D_7=A_3[x_2;\sigma]$, where $A_3$ is the algebra on $x_1,x_3,x_4$ with the three modified relations, and $\sigma=\operatorname{diag}(q_{12},q_{23}^{-1},q_{24}^{-1})$ on $(x_1,x_3,x_4)$. When $t_1,t_2,t_3$ are nonzero the relations of $A_3$ are cyclic, so no ordering of these generators gives an iterated Ore extension.
\end{enumerate}
In (1)--(5), when $t$ and $s$ are nonzero, the conditions on $Q$ (and on $\theta$) for the Ore data to exist cut out exactly the stratum, for $\mathcal D_4$ both cosets. For $\mathcal D_6$ they include the value of $\theta$ in Table \ref{tab:dim2}. In (6), $\sigma$ preserves the relations of $A_3$ if and only if $q_{12}q_{24}^2=q_{23}$, $q_{12}q_{23}^2=q_{24}$ and $q_{12}^2q_{23}q_{24}=1$. These hold on all three cosets.

The algebra $A_3$ is a three-dimensional Sklyanin algebra for general parameters. To see this, write its relations in the cyclic order $x_1,x_3,x_4$:
\[
x_3x_1=v\,x_1x_3+t_1x_4^2,\qquad x_4x_3=v\,x_3x_4+t_3x_1^2,\qquad x_1x_4=v\,x_4x_1-vt_2x_3^2 .
\]
Let $d_4=t_1$, $d_1=t_3$ and $d_3=-vt_2$ be the coefficients of the squares, choose $\lambda_i$ with $\lambda_i^3=d_i$, and put $x_i'=\lambda_ix_i$. In the relations for the $x_i'$ all three squares have the coefficient $\lambda_1\lambda_3\lambda_4$, which is the usual form of a Sklyanin algebra. So $A_3$ is AS-regular for general parameters \cite{Artin2007SomeAA}, and so is its Ore extension $\mathcal D_7$.

We do not know such a form for $\mathcal D_8$, whose relations are written out in Remark \ref{rem:D8}; we have not shown that none exists. In the variables $x_1,\dots,x_4$ there is none of either kind. Suppose that the coefficients of $\mathcal D_8$ are general. An iterated Ore extension adjoining the variables in some order needs each modified relation to express the product of the later variable with an earlier one through earlier variables. The relations of $x_1,x_2$ and of $x_3,x_4$ would force $x_3,x_4$ to precede $\max(x_1,x_2)$ and $x_1,x_2$ to precede $\max(x_3,x_4)$, which is impossible. The form $A_3[x_2;\sigma]$ of $\mathcal D_7$ uses a variable, $x_2$, that only $q$-commutes with the other three; for a general member of $\mathcal D_8$ every variable occurs in a modified relation, so none of $x_1,\dots,x_4$ has this property.
\end{remark}
\begin{remark}[the two strata of $\mathcal F_3$]\label{rem:F3pm}
The family with $q_{14}=\pm1$ has two strata, with different supports. At $q_{14}=-1$ the support consists of the two weights, and the family is $\mathcal F_3^-$. At $q_{14}=1$ the weight $(1,-1,-1,1)$ also occurs, and the family $\mathcal F_3^+$ is the slice $u=0$ of $\mathcal G$ (Table \ref{tab:candidates}), so it is not a component.
\end{remark}

\begin{table}[H]
\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{|c|>{\raggedright\arraybackslash}p{2.5cm}|>{\raggedright\arraybackslash}p{3.0cm}|>{\raggedright\arraybackslash}p{5.2cm}|c|c|}
\hline
& weights & restrictions on $Q$ & modified relations & params & $\dim$\\\hline
$\mathcal G$ & $(0,-1,-1,2)$, $(2,-1,-1,0)$, $(1,-1,-1,1)$ & $q_{14}=1$, $q_{12}q_{13}=1$, $q_{24}q_{34}=1$ & $x_3x_2=q_{23}x_2x_3+t\,x_4^2+u\,x_1x_4+s\,x_1^2$ & 4 & 3\\\hline
$\mathcal J$ & $(1,0,0,-1)$ & $q_{14}=1$, $q_{12}q_{24}=1$, $q_{13}q_{34}=1$ & $x_4x_1=x_1x_4+a\,x_1^2$,\newline $x_4x_2=q_{24}x_2x_4+b\,x_1x_2$,\newline $x_4x_3=q_{34}x_3x_4+c\,x_1x_3$ & 5 & 3\\\hline
\end{tabular}
\caption{Candidate families on strata of dimension $3$. The column ``params'' is the number of parameters modulo the torus. The family $\mathcal G$ defines a component (Proposition \ref{prop:families}). The family $\mathcal J$ does not: it lies in $\cQ$ (Proposition \ref{prop:jordan}).}\label{tab:candidates}
\end{table}
\begin{remark}\label{rem:GJ}
\begin{itemize}
\item \emph{$\mathcal G$.} All three pairs of its weights are unobstructed, and their naive families are flat, i.e.\ adding the unit terms with no correction already gives a flat family. Note $\gamma_3=\tfrac12(\gamma_1+\gamma_2)$, so $u^2/(ts)$ is invariant under the torus: the family has $3+1$ parameters. The relation adds a binary quadratic form in the commuting variables $x_1,x_4$. A change of basis of $\langle x_1,x_4\rangle$ that fixes $x_2,x_3$ and is neither diagonal nor antidiagonal preserves $\KQ$ only if $x_1$ and $x_4$ have the same commutation rules with $x_2,x_3$, which the restrictions do not force. So $\mathcal G$ need not reduce to $\mathcal F_3^+$.
\item \emph{$\mathcal J$.} The weight $e_1-e_4$ has three classes, and the family using all three is flat (Proposition \ref{prop:single}). The torus rescales $(a,b,c)$ jointly, so there are $3+2$ parameters. It is an Ore extension $\K_{Q}[x_1,x_2,x_3][x_4;\sigma,\delta]$ with $\delta(x_1)=ax_1^2$, $\delta(x_2)=bx_1x_2$, $\delta(x_3)=cx_1x_3$. On the stratum, $x_1$ and $x_4$ commute and have the same commutation rules with $x_2,x_3$, so $\GL_2$ acts on $\langle x_1,x_4\rangle$ by automorphisms of $\KQ$. In particular $x_1\leftrightarrow x_4$ exchanges $\mathcal J$ with its mirror (weight $e_4-e_1$). In fact $\mathcal J$ is a degeneration of quantum polynomial rings (Example \ref{ex:jordan}), so it is not a new component (Proposition \ref{prop:jordan}).
\end{itemize}
\end{remark}

%======================================================================
\section{Completeness}\label{sec:completeness}

We determine the components of $M$ through $R_Q$ when $Q$ is a proper point of a stratum of dimension at least three, and when $Q$ is a general point of a stratum of dimension two. Relabelling the variables is a change of basis of $V$, so it does not change a component. If a stratum is replaced by its image under a permutation in $S_4$, the components through its points are the same.

One component $C$ can have several \emph{branches} at a point $p$, that is, the completion $\widehat{\mathcal O}_{C,p}$ can have several minimal primes, and these can correspond to different weights.

\begin{table}[H]
\centering\small
\begin{tabular}{|c|>{\raggedright\arraybackslash}p{5.2cm}|c|>{\raggedright\arraybackslash}p{5.6cm}|}
\hline
codim & support & $\dim\HH^2_0$ & components through $R_Q$\\\hline
0 & none & 6 & $\cQ$\\
2 & $(0,-1,-1,2)$ & 7 & $\cQ$, $\mathcal F_1$\\
2 & $(-1,-1,1,1)$ & 7 & $\cQ$, $\mathcal F_2$\\
3 & $(-1,-1,1,1)$, $(1,1,-1,-1)$ & 8 & $\cQ$, $\mathcal F_2$ (two branches)\\
3 & $(0,-1,-1,2)$, $(2,-1,-1,0)$ [$q_{14}=-1$] & 8 & $\cQ$, $\mathcal F_1$ (two branches), $\mathcal F_3^-$\\
3 & $(0,-1,-1,2)$, $(2,-1,-1,0)$, $(1,-1,-1,1)$ [$q_{14}=1$] & 9 & $\cQ$, $\mathcal F_1$ (two branches), $\mathcal F_2$, $\mathcal G$\\
3 & $(1,0,0,-1)$, $(-1,0,0,1)$ & 12 & $\cQ$\\\hline
\end{tabular}
\caption{The strata of dimension $\ge3$, up to $S_4$, and the components of $M$ that contain $R_Q$ for a proper point $Q$ of the stratum (Propositions \ref{prop:local} and \ref{prop:jordan}). Where the number of branches is not given it is one.}\label{tab:dim3}
\end{table}

\subsection{The germ of $M$ at a quantum polynomial ring}\label{subsec:local}
Fix $Q\in T$ and put $p=R_Q$. Let $\mathcal S$ be the ring of polynomial functions on $T_pM$, with $\mathfrak n=\mathcal S_{>0}$, and let $I_p\subseteq\mathcal S$ be the ideal of the tangent cone of $M$ at $p$, that is, the kernel of $\mathcal S\to\operatorname{gr}\mathcal O_{M,p}$. Recall that $T_pM/T_p(\GL(V)\cdot p)=\HH^2(\KQ)_0$.

\begin{lemma}\label{lem:cone}
For $v\in T_pM$ let $\bar v$ be its image in $\HH^2(\KQ)_0$. The coordinates of the quadratic map $T_pM\to\HH^3(\KQ)_0$, $v\mapsto\ob(\bar v)$, lie in $I_p$.
\end{lemma}
\begin{proof}
Choose coordinates and write $\widehat{\mathcal O}_{M,p}=\widehat{\mathcal S}/\widehat I$ with $\widehat I\subseteq\mathfrak n^2\widehat{\mathcal S}$. The part $I_2$ of $I_p$ of degree two is the space of quadratic parts of elements of $\widehat I$. So $\widehat I$ maps to zero in $\mathcal S/(\mathfrak n^3+(I_2))$. This defines a point of $M$ over this ring, and it lifts the universal tangent vector, which is defined over $\mathcal S/\mathfrak n^2$. Hence the obstruction to lifting the universal tangent vector vanishes. This obstruction depends only on the class of the vector in $\HH^2$, and it is the image of $v\mapsto\ob(\bar v)$ in $\HH^3(\KQ)_0\otimes\mathcal S_2/I_2$.
\end{proof}

Suppose now that no weight of the form $e_k-e_l$ occurs at $Q$, and let $S$ be the support of $Q$. Every $\gamma\in S$ has exactly two entries $-1$ and one unit term $e_\gamma$. The stabilizer of $p$ in $\GL(V)$ has dimension four, so the orbit of $p$ has dimension $12$. For $J\subseteq S$ let $B_J$ be the connected component of $\overline T_J$ that contains $Q$. In characteristic zero $\overline T_J$ is smooth, so $T_QB_J=\bigcap_{\gamma\in J}T_QB_{\{\gamma\}}$. Put
\[
E_J=T_p(\GL(V)\cdot p)\oplus T_QB_J\oplus\bigoplus_{\gamma\in J}\K e_\gamma\subseteq T_pM,\qquad \dim E_J=12+\dim B_J+|J|.
\]
In particular $E_\varnothing$ is the image of the differential of $(g,Q')\mapsto g\cdot R_{Q'}$ at $(1,Q)$.

A \emph{$J$-family at $Q$} is a morphism $(Q',t)\mapsto R_{Q',t}$ to $M$ from an open neighbourhood of $(Q,0)$ in $B_J\times\mathbb A^J$, such that $R_{Q',0}=R_{Q'}$ and such that the derivative at $(Q,0)$ in the direction of the coordinate $t_\gamma$ is a nonzero multiple of $e_\gamma$ modulo $T_p(\GL(V)\cdot p)$. So the tangent space of its $\GL(V)$-saturation at $p$ contains $E_J$.

\begin{theorem}\label{thm:germ}
Let $Q\in T$ have support $S$. Suppose that no weight $e_k-e_l$ occurs at $Q$, and that $S$ contains at most one pair of opposite weights. Among the subspaces $E_J$, where $J\subseteq S$ contains no pair of opposite weights, let $E_{J_1},\dots,E_{J_m}$ be the maximal ones. Suppose that there is a $J_i$-family at $Q$ for each $i$. Then:
\begin{enumerate}
\item $M$ is reduced at $R_Q$, and it has exactly $m$ branches there, which are smooth with tangent spaces $E_{J_1},\dots,E_{J_m}$;
\item the components of $M$ through $R_Q$ are the closures of the $\GL(V)$-saturations of the $J_i$-families.
\end{enumerate}
\end{theorem}
\begin{proof}
Let $\Delta$ be the set of all $J\subseteq S$ that contain no pair of opposite weights. Let $u$ be the component of a tangent vector in $T_QT$, and let $t_\gamma$ be the coordinate of $e_\gamma$.

\emph{Quadratic equations.} For $\gamma\in S$ let $T_QB_{\{\gamma\}}^\perp$ be the space of linear forms in $u$ that vanish on $T_QB_{\{\gamma\}}$. Let $K\subseteq\mathcal S$ be the ideal generated by the products $t_\gamma\ell$ with $\gamma\in S$ and $\ell\in T_QB_{\{\gamma\}}^\perp$, and by $t_\gamma t_{-\gamma}$ if $\gamma,-\gamma\in S$. We claim that $K\subseteq I_p$. By Lemma \ref{lem:cone} it suffices to look at the weight components of
\[
\ob\bigl(u+\textstyle\sum_{\gamma\in S}t_\gamma e_\gamma\bigr)=\sum_{\gamma\in S}t_\gamma[u,e_\gamma]+\tfrac12\sum_{\gamma,\delta\in S}t_\gamma t_\delta[e_\gamma,e_\delta].
\]
If $\gamma,\delta\in S$ are not opposite, then $\{\gamma,\delta\}\in\Delta$, so $E_{\{\gamma,\delta\}}\subseteq E_{J_i}$ for some $i$, and $\gamma,\delta\in J_i$. The $J_i$-family over the point $Q$ shows that $ae_\gamma+be_\delta$ extends to second order for all $a,b\in\K$. So $[e_\gamma,e_\delta]=0$. Hence for $\gamma\in S$ the component of weight $\gamma$ is $t_\gamma[u,e_\gamma]$. Let $i,j$ be the places where $\gamma$ has the entry $-1$. By Theorem \ref{thm:logbracket}, up to signs of the basis elements,
\[
[u,e_\gamma]=y^\gamma\,\iota_\gamma u\wedge E_i\wedge E_j ,
\]
and both terms $y^\gamma E_l\wedge E_i\wedge E_j$ with $l\notin\{i,j\}$ are classes of $\HH^3(\KQ)_0$, since $\gamma\in C_Q$. As in the proof of Corollary \ref{cor:cross}, their coefficients are, up to sign, the logarithmic derivatives along $u$ of the two characters $\chi_{\gamma,l}$ that define $\overline T_{\{\gamma\}}$. These two forms span $T_QB_{\{\gamma\}}^\perp$. If $\gamma,-\gamma\in S$, the component of weight $0$ is $t_\gamma t_{-\gamma}[e_\gamma,e_{-\gamma}]$, and the bracket is nonzero by Proposition \ref{prop:opposite}, up to a permutation of the variables. This proves the claim.

\emph{The ideal $K$.} Let $I(E_J)\subseteq\mathcal S$ be the ideal of $E_J$. It is generated by the $t_\gamma$ with $\gamma\notin J$ and by the spaces $T_QB_{\{\gamma\}}^\perp$ with $\gamma\in J$. We claim that
\[
K=\bigcap_{J\in\Delta}I(E_J)=\bigcap_{i=1}^mI(E_{J_i}).
\]
The second equality is clear. All of these ideals are homogeneous for the grading by monomials in the $t_\gamma$, so we compare the coefficients of each monomial in the $t_\gamma$. Let $D\subseteq S$ be the set of $\gamma$ for which $t_\gamma$ divides the monomial. If $D\notin\Delta$, then there is no condition on either side. If $D\in\Delta$, then for $K$ the condition is that the coefficient lies in the ideal generated by the $T_QB_{\{\gamma\}}^\perp$, $\gamma\in D$. In the intersection this is the condition for $J=D$. For $J\supseteq D$ the condition is weaker, and for $J\not\supseteq D$ there is none.

\emph{Branches.} Let $G'\subseteq\GL(V)$ be a smooth locally closed subvariety through $1$ whose tangent space at $1$ is a complement of the Lie algebra of the diagonal torus, which is the stabilizer of $p$ in $\mathfrak{gl}(V)$. Let $N_i$ be the source of the $J_i$-family. The map $G'\times N_i\to M$, $(g,n)\mapsto g\cdot R_n$, has an injective differential at $(1,(Q,0))$, with image $E_{J_i}$. So it induces a surjection from $\widehat{\mathcal O}_{M,p}$ onto a power series ring. Let $P_i\subseteq\widehat{\mathcal S}$ be the kernel of the composition with $\widehat{\mathcal S}\to\widehat{\mathcal O}_{M,p}$. It is prime, its initial ideal is $I(E_{J_i})$, and $\widehat I\subseteq P_1\cap\dots\cap P_m$. Taking initial ideals, we get
\[
K\subseteq I_p=\operatorname{in}(\widehat I)\subseteq\operatorname{in}(P_1\cap\dots\cap P_m)\subseteq\bigcap_iI(E_{J_i})=K .
\]
So $\widehat I$ and $P_1\cap\dots\cap P_m$ have the same initial ideal, and since one contains the other they are equal. Hence $\widehat{\mathcal O}_{M,p}$ is reduced, and so is $\mathcal O_{M,p}$. If $P_i\subseteq P_j$, then $E_{J_j}\subseteq E_{J_i}$, and so $i=j$. So the $P_i$ are the minimal primes over $\widehat I$. This proves (1).

\emph{Components.} Let $C$ be a component of $M$ through $p$. Its prime ideal in $\mathcal O_{M,p}$ is minimal, so it is the contraction of the minimal prime $P_i/\widehat I$ for some $i$. Hence $C$ is the closure of the image of a neighbourhood of $(1,(Q,0))$ in $G'\times N_i$. So $C$ is contained in the closure of the $\GL(V)$-saturation of the $J_i$-family. This closure is irreducible, so it is equal to $C$. Conversely, each $P_i/\widehat I$ contracts to a minimal prime of $\mathcal O_{M,p}$, since $\mathcal O_{M,p}\to\widehat{\mathcal O}_{M,p}$ is flat. This proves (2).
\end{proof}

\subsection{The components through $R_Q$}\label{subsec:through}
There are thirteen $S_4$-orbits of strata of dimension two (computer calculation). Eleven of them are represented by the twelve cosets of Table \ref{tab:dim2}, since the permutation $(1\,3)$ exchanges the two twisted cosets of $\mathcal D_7$. The other two are represented by the strata
\[
B'=\{(1,\alpha,\alpha^{-1},\beta,\beta^{-1},\alpha^{-1}\beta^{-1})\},\qquad
B''=\{(1,\alpha,\alpha^{-1},\alpha,\alpha^{-1},v)\},
\]
where the order of the coordinates is $(q_{12},q_{13},q_{14},q_{23},q_{24},q_{34})$. The support of $B'$ consists of $\pm(-1,-1,1,1)$, $(0,2,-1,-1)$ and $(2,0,-1,-1)$. The support of $B''$ consists of $\pm(1,-1,0,0)$, $(1,1,-1,-1)$, $(0,2,-1,-1)$ and $(2,0,-1,-1)$. See Table \ref{tab:strata2}.

\begin{table}[H]
\centering\small
\begin{tabular}{|c|c|l||c|c|l|}
\hline
stratum & orbit & components through $R_Q$ & stratum & orbit & components through $R_Q$\\\hline
$\mathcal D_1$ & 12 & $\cQ$, $\mathcal F_1$ (2), $\mathcal D_1$ & $\mathcal D_6$, $q_{12}=v$ & 12 & $\cQ$, $\mathcal F_1$ (2), $\mathcal D_6$\\
$\mathcal D_2$ & 24 & $\cQ$, $\mathcal F_1$ (2), $\mathcal D_2$ & $\mathcal D_6$, $q_{12}=-v$ & 12 & $\cQ$, $\mathcal F_1$ (2), $\mathcal D_6$\\
$\mathcal D_3$ & 24 & $\cQ$, $\mathcal F_1$, $\mathcal F_2$, $\mathcal D_3$ & $\mathcal D_7$, $\zeta=1$ & 4 & $\cQ$, $\mathcal F_1$ (3), $\mathcal D_7$\\
$\mathcal D_4$, $q_{23}=1$ & 12 & $\cQ$, $\mathcal F_2$ (2), $\mathcal D_4$ & $\mathcal D_7$, $\zeta\ne1$ & 8 & $\cQ$, $\mathcal F_1$ (3), $\mathcal D_7$\\
$\mathcal D_4$, $q_{23}=-1$ & 12 & $\cQ$, $\mathcal F_2$ (2), $\mathcal D_4$ & $\mathcal D_8$ & 6 & $\cQ$, $\mathcal F_1$ (2), $\mathcal F_2$, $\mathcal F_3^-$, $\mathcal D_8$\\
$\mathcal D_5$ & 24 & $\cQ$, $\mathcal F_1$, $\mathcal F_2$, $\mathcal D_5$ & $B'$, $B''$ & 6, 6 & $\cQ$, $\mathcal F_1$, $\mathcal F_2$, $\mathcal G$\\\hline
\end{tabular}
\caption{The $162$ strata of dimension two. A family stands for its coset in Table \ref{tab:dim2}, and the column ``orbit'' gives the size of the $S_4$-orbit. The components are those that contain $R_Q$ for a proper point $Q$ of the stratum, where for $B'$ we also assume $\alpha+\beta\ne0$ (Propositions \ref{prop:local} and \ref{prop:two}). A number in parentheses is a number of branches. For $\mathcal D_4$, $\mathcal D_6$ and $\mathcal D_7$ the last component is the one defined by the same coset.}\label{tab:strata2}
\end{table}

\begin{proposition}\label{prop:local}
Let $Q$ be a proper point of one of the first six strata of Table \ref{tab:dim3}, or of one of the cosets of Table \ref{tab:dim2}. Then $M$ is reduced at $R_Q$, its branches there are smooth, and the components of $M$ through $R_Q$ are those given in Tables \ref{tab:dim3} and \ref{tab:strata2}.
\end{proposition}
\begin{proof}
We apply Theorem \ref{thm:germ}. For $J=\varnothing$ the family is $f$, and it gives $\cQ$. For $J=\{\gamma\}$ we have $\dim B_J=4$, and the family is, up to a permutation of the variables, $\mathcal F_1$ if $\gamma$ is of type $2e_k-e_i-e_j$ and $\mathcal F_2$ if $\gamma$ is of type $e_k+e_l-e_i-e_j$. If $|J|\ge2$ then $\dim B_J\le3$. So $E_J$ is maximal when $|J|\le1$. This settles the strata of codimension at most two, and the stratum with support $\pm(-1,-1,1,1)$, where $J=S$ is not allowed. In the other cases $S$ contains no opposite weights.

\emph{The stratum with support $(0,-1,-1,2)$, $(2,-1,-1,0)$.} Here $B_S$ is given by $q_{14}=-1$, $q_{12}q_{13}=1$ and $q_{24}q_{34}=1$. The family for $J=S$ is $\mathcal F_3^-$.

\emph{The stratum with support $(0,-1,-1,2)$, $(2,-1,-1,0)$, $(1,-1,-1,1)$.} For any two of these weights, the conditions of Remark \ref{rem:CQ} define, on the component through $Q$, the same subtorus $q_{14}=1$, $q_{12}q_{13}=1$, $q_{24}q_{34}=1$. So $B_J=B_S$ and $E_J\subseteq E_S$ if $|J|\ge2$. The family for $J=S$ is $\mathcal G$.

\emph{The cosets of $\mathcal D_1,\dots,\mathcal D_6$.} The support consists of the two weights in Table \ref{tab:dim2}, and $B_S$ is the coset. The family for $J=S$ is that of the table. For $\mathcal D_6$ with $q_{12}=v$ it is defined near $(Q,0)$, because at a proper point $u^2v\ne1$ (Remark \ref{rem:poleC}).

\emph{The cosets of $\mathcal D_7$.} The support consists of the three weights in the table. The characters of any two of them have rank four, so $B_J=B_S$ and $E_J\subseteq E_S$ if $|J|\ge2$. The family for $J=S$ is $\mathcal D_7$.

\emph{The coset of $\mathcal D_8$.} The support is $\gamma=(-1,-1,1,1)$, $\delta=(0,2,-1,-1)$, $\delta'=(2,0,-1,-1)$. The conditions for $\gamma$ are $q_{13}q_{23}q_{34}=1$ and $q_{34}=q_{14}q_{24}$, and those for $\delta$ are $q_{13}q_{14}=q_{12}^2$ and $q_{23}q_{24}=1$. Together they give $q_{12}^2=q_{13}q_{14}=1$, and so $\delta'$ occurs as well. So $B_{\{\gamma,\delta\}}=B_S$, and in the same way $B_{\{\gamma,\delta'\}}=B_S$. The conditions for $\delta$ and $\delta'$ give $q_{12}=-1$ and $q_{13}q_{14}=q_{23}q_{24}=1$ on the component through $Q$. So $\dim B_{\{\delta,\delta'\}}=3$, and the family for $J=\{\delta,\delta'\}$ is $\mathcal F_3^-$, up to a permutation of the variables. The family for $J=S$ is $\mathcal D_8$ (Remark \ref{rem:D8}).
\end{proof}

\subsection{The Jordan stratum}\label{subsec:jordan}
Let $B_{\mathrm{Jor}}$ be the stratum where $e_1-e_4$ occurs: $q_{14}=1$, $q_{24}=q_{12}^{-1}$, $q_{34}=q_{13}^{-1}$. On it $-(e_1-e_4)$ occurs too, and at its proper points $\dim\HH^2(\KQ)_0=12$. Put $U=\langle x_1,x_4\rangle$.

\begin{lemma}\label{lem:GL2}
For every $Q\in B_{\mathrm{Jor}}$, the group $\GL(U)$, acting on $U$ and fixing $x_2,x_3$, acts on $\KQ$ by graded automorphisms.
\end{lemma}
\begin{proof}
The relations are $[x_4,x_1]=0$, $x_2u=q_{12}\,ux_2$ and $x_3u=q_{13}\,ux_3$ for $u\in U$ (using $q_{24}=q_{12}^{-1}$ and $q_{34}=q_{13}^{-1}$), and $x_3x_2=q_{23}x_2x_3$. All of these are $\GL(U)$-invariant.
\end{proof}

So the stabilizer of $\KQ$ contains the reductive group $\GL(U)\times\Gm^2$, and $\HH^2(\KQ)_0$ is a representation of it. Let $L$ be the $3$-dimensional space with a basis indexed by the ``slots'' $U$, $x_2$, $x_3$.

\begin{lemma}\label{lem:HHJ}
Let $Q$ be a proper point of $B_{\mathrm{Jor}}$. As a $\GL(U)$-representation, $\HH^2(\KQ)_0\cong H_0\oplus(\mathfrak{sl}(U)\otimes L)$, where $H_0$ is trivial of dimension $3$:
\begin{itemize}
\item $H_0$ is the tangent space of $B_{\mathrm{Jor}}$, i.e.\ the directions $q_{12}$, $q_{13}$, $q_{23}$ moving within $B_{\mathrm{Jor}}$.
\item For the slots $x_2,x_3$, $\varphi\in\mathfrak{sl}(U)$ gives the deformation $x_ku=q_{1k}\,ux_k+\varepsilon\,\varphi(u)x_k$.
\item For the slot $U$, $\varphi$ gives the deformation $[x_4,x_1]=\varepsilon f_\varphi$, where $f_\varphi\in S^2U$ corresponds to $\varphi$ under $S^2U\otimes\det U^{-1}\cong\mathfrak{sl}(U)$.
\end{itemize}
With $h=\operatorname{diag}(1,-1)$, $e=E_{14}$ (sending $x_4\mapsto x_1$) and $f=E_{41}$:
\begin{itemize}
\item $h\otimes L$ consists of the weight-$0$ directions transverse to $B_{\mathrm{Jor}}$ in $T_pf(T)$;
\item $e\otimes L$ consists of the weight-$(e_1-e_4)$ classes;
\item $f\otimes L$ consists of the weight-$(e_4-e_1)$ classes.
\end{itemize}
\end{lemma}
\begin{proof}
The listed deformations are first-order deformations, and the representatives in Appendix \ref{app:weights} show they are the unit-term classes. By Remark \ref{rem:hh2check} they span $\HH^2_0$, which has dimension $3+9=12$.
\end{proof}

\begin{lemma}\label{lem:obJ}
Write a tangent vector as $u+A$, with $u\in H_0$ and $A=\sum_iX_i\otimes m_i\in\mathfrak{sl}(U)\otimes L$. Then
\[
\ob(u+A)=\Phi\Bigl(\textstyle\sum_{i<j}[X_i,X_j]\otimes m_i\wedge m_j\Bigr)
\]
for an injective $\GL(U)$-equivariant linear map $\Phi\colon\mathfrak{sl}(U)\otimes\wedge^2L\to\HH^3(\KQ)_0$. In particular, identifying $\mathfrak{sl}(U)\otimes L$ with $3\times3$ matrices via $\mathfrak{sl}(U)\cong\K^3$, the components of $\ob$ span the nine $2\times2$ minors.
\end{lemma}
\begin{proof}
The map $\ob$ is a $\GL(U)$-equivariant quadratic map. We show that only its $\wedge^2$ part survives.
\begin{itemize}
\item \emph{Terms involving $u$.} We have $\ob(u)=0$, and the cross terms $[u,A]$ vanish. For $A\in h\otimes L$ this holds because $u$ and $A$ are tangent to the smooth $f(T)$. For $A\in e\otimes L$ or $f\otimes L$ it holds because the single-weight families are flat over $B_{\mathrm{Jor}}$ (Proposition \ref{prop:single}).
\item \emph{Decomposition.} The remaining quadratic map is defined on
\[
S^2(\mathfrak{sl}\otimes L)=(S^2\mathfrak{sl}\otimes S^2L)\oplus(\wedge^2\mathfrak{sl}\otimes\wedge^2L),\qquad S^2\mathfrak{sl}=\K\oplus V_4,\quad \wedge^2\mathfrak{sl}\cong\mathfrak{sl}.
\]
\item \emph{The $V_4$ part.} The representation $V_4$ has a vector of torus weight $2(e_1-e_4)$. This weight has an entry $-2$, so it does not occur in $\HH^3$. So no copy of $V_4$ occurs in $\HH^3$, and the $V_4$ part is zero.
\item \emph{The $\K$ part.} It is an equivariant map $\psi\colon S^2L\to\HH^3$, and its value on $(h\otimes m)(h\otimes m')$ is $\kappa(h,h)\,\psi(mm')$, where $\kappa$ is the Killing form. Since $\ob$ vanishes on $h\otimes L\subset T_pf(T)$, we get $\psi=0$.
\item \emph{The $\wedge^2$ part.} What remains is $\ob(A)=\Phi\bigl(\sum_{i<j}[X_i,X_j]\otimes m_i\wedge m_j\bigr)$ with $\Phi$ equivariant. So $\Phi=\mathrm{id}_{\mathfrak{sl}}\otimes\varphi$ with $\varphi\colon\wedge^2L\to\Hom_{\GL(U)}(\mathfrak{sl},\HH^3)$. On $A=e\otimes a+f\otimes b$ the formula gives $\Phi(h\otimes a\wedge b)$. By Theorem \ref{thm:logbracket} and the display below, the span of these obstructions has dimension $3$. So $\varphi$ is injective, and hence so is $\Phi$.
\end{itemize}
Under $\mathfrak{sl}(U)\cong(\K^3,\times)$, the components of $[X_i,X_j]$ are the $2\times2$ minors of the matrix with columns $X_1,X_2,X_3$.
\end{proof}
Explicitly, let $a=(a_1,a_2,a_3)$ be the coefficients of the terms $y^{e_1-e_4}E_{14}$, $y^{e_1-e_4}E_{24}$, $y^{e_1-e_4}E_{34}$, and let $b=(b_1,b_2,b_3)$ be those of $y^{e_4-e_1}E_{14}$, $y^{e_4-e_1}E_{12}$, $y^{e_4-e_1}E_{13}$. In these bases the bracket $\{\ ,\ \}$ is the cross product of $a$ and $b$ up to scaling the components:
\[
2(a_2b_1-a_1b_2)E_{124}+2(a_3b_1-a_1b_3)E_{134}+(a_2b_3-a_3b_2)(E_{123}-E_{234}).
\]

\begin{proposition}\label{prop:jordan}
Let $Q$ be a proper point of $B_{\mathrm{Jor}}$. Then $\cQ$ is the only component of $M$ through $R_Q$, and it has one branch there. In particular, the family $\mathcal J$ lies in $\cQ$ and does not define a component.
\end{proposition}
\begin{proof}
Put $p=R_Q$. The stabilizer of $p$ in $\GL(V)$ has identity component $\GL(U)\times\Gm^2$, of dimension $6$. So the orbit of $p$ has dimension $10$, and $\dim T_pM=10+12=22$. Let $\mathcal S$ and $I_p$ be as in Section \ref{subsec:local}, so $\mathcal S$ is a polynomial ring in $22$ variables.

\emph{The tangent cone.} By Lemma \ref{lem:cone} the coordinates of $v\mapsto\ob(\bar v)$ lie in $I_p$. By Lemma \ref{lem:obJ} they span the $2\times2$ minors of the generic $3\times3$ matrix in $\mathfrak{sl}(U)\otimes L$. Let $P\subset\mathcal S$ be the ideal generated by these minors. It is prime, and $\dim\mathcal S/P=10+3+5=18$. The ring $\mathcal S/I_p=\operatorname{gr}\mathcal O_{M,p}$ has dimension $\dim_pM\ge\dim\cQ=18$. Since $P\subseteq I_p$ and $P$ is prime with $\dim\mathcal S/P=18$, we get $P=I_p$.

\emph{Conclusion.} So $\operatorname{gr}\mathcal O_{M,p}$ is a domain, and hence $\widehat{\mathcal O}_{M,p}$ is a domain. So $M$ is irreducible at $p$, with one branch, of dimension $18$, and it coincides with $\cQ$ there. The family $\mathcal J$ contains $R_Q$ for all $Q\in B_{\mathrm{Jor}}$, so it lies in $\cQ$.
\end{proof}

\begin{example}[the degeneration explicitly]\label{ex:jordan}
Let $Q\in B_{\mathrm{Jor}}$, $\varepsilon\ne0$, and let $Q(\varepsilon)$ have
\[
q_{14}=1+\varepsilon a',\qquad q_{24}=q_{12}^{-1}(1+\varepsilon b'),\qquad q_{34}=q_{13}^{-1}(1+\varepsilon c'),
\]
and the other entries as in $Q$. In $\K_{Q(\varepsilon)}[x]$ substitute $x_4=X_4+(\lambda/\varepsilon)\,x_1$. The relations become
\begin{align*}
X_4x_1&=q_{14}x_1X_4+\lambda a'\,x_1^2,\\
X_4x_2&=q_{24}x_2X_4+\lambda b'\,x_1x_2,\\
X_4x_3&=q_{34}x_3X_4+\lambda c'\,x_1x_3,
\end{align*}
with the others unchanged. As $\varepsilon\to0$ these tend to the relations of $\mathcal J$ with $(a,b,c)=\lambda(a',b',c')$, which is arbitrary. So every member of $\mathcal J$ is a limit of quantum polynomial rings.
\end{example}

\begin{remark}\label{rem:ekel}
The same applies to every weight $e_k-e_l$: wherever it occurs, the stabilizer contains $\GL(\langle x_k,x_l\rangle)$, and the deformations of that weight alone are degenerations of quantum polynomial rings.
\end{remark}
\subsection{The strata $B'$ and $B''$}\label{subsec:two}
Theorem \ref{thm:germ} does not apply on the last two strata of dimension two. On $B''$ the weights $\pm(1,-1,0,0)$ occur. At a proper point of $B'$, the pair $(-1,-1,1,1)$, $(0,2,-1,-1)$ is unobstructed at second order. If $\alpha+\beta\ne0$, no formal two-parameter deformation realizes both first-order terms (see the paragraph following Lemma \ref{lem:overlap}).

\begin{proposition}\label{prop:two}
Let $Q$ be a proper point of $B''$, or a proper point of $B'$ with $\alpha+\beta\neq0$. The components of $M$ through $R_Q$ are $\cQ$, $\mathcal F_1$, $\mathcal F_2$ and $\mathcal G$.
\end{proposition}

All four contain $R_Q$. For $\mathcal F_1$ and $\mathcal F_2$ this holds because of the weights $(2,0,-1,-1)$ and $(1,1,-1,-1)$. For $\mathcal G$ it holds because, after a permutation of the variables, its base is the subtorus $q_{12}=q_{13}q_{14}=q_{23}q_{24}=1$, which contains $B'$ and $B''$. The rest of this subsection shows that there are no others.

\subsubsection*{The slice}
Let $\mathbb A$ be the affine chart of the Grassmannian that consists of the graphs of linear maps from $R_Q$ to the span of the monomials $x_ix_j$ with $i\le j$. The point $p=R_Q$ is the origin. Let $\Sigma\subset\mathbb A$ be a $\Gm^4$-stable linear subspace that is complementary to $T_p(\GL(V)\cdot p)$, and let $X=M\cap\Sigma$, as a scheme.

\begin{lemma}[slice]\label{lem:slice}
\begin{enumerate}
\item The irreducible components of $M$ through $p$ are the closures of $\GL(V)\cdot W$, where $W$ runs through the irreducible components of $X$ through $p$.
\item $T_pX\cong\HH^2(\KQ)_0$, $\Gm^4$-equivariantly.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $U'\subset\GL(V)\times\Sigma$ be the open subset of pairs $(g,\sigma)$ with $g\sigma\in\mathbb A$. The map $U'\to\mathbb A$, $(g,\sigma)\mapsto g\sigma$, is smooth at $(1,p)$, since its differential there is onto. Since $M$ is $\GL(V)$-stable, the square
\[
\begin{array}{ccc}
U'\cap(\GL(V)\times X)&\longrightarrow&M\cap\mathbb A\\
\downarrow&&\downarrow\\
U'&\longrightarrow&\mathbb A
\end{array}
\]
is cartesian. So the top map is smooth at $(1,p)$. Smooth maps are open, and the preimage of an irreducible component is a union of irreducible components. This gives (1), since $\GL(V)$ is irreducible. For (2), $T_pX=T_pM\cap\Sigma\cong T_pM/T_p(\GL(V)\cdot p)$.
\end{proof}

In this subsection we write $x,y,z,w$ for $x_1,x_2,x_3,x_4$, and $U=\langle x,y\rangle$.

\begin{lemma}\label{lem:normalform}
Near $p$, every point of $X$ is given by relations of the form
\begin{equation}\label{eq:normalform}
\begin{aligned}
yx&=\kappa\,xy+r\,x^2+s\,y^2+a\,zw, &\qquad wz&=\nu\,zw+c\,x^2+d\,xy+b\,y^2,\\
zt&=L(t)\,z, & wt&=N(t)\,w\qquad(t\in U),
\end{aligned}
\end{equation}
with $L,N\in\GL(U)$ and $\kappa,\nu\ne0$. If $Q\in B''$ then $a=0$ on $X$. If $Q\in B'$ then we can choose $\Sigma$ such that $L$ is diagonal on $X$.
\end{lemma}
\begin{proof}
The one-parameter subgroup of $\Gm^4$ with exponents $(0,0,1,-1)$ pairs to zero with every weight in the support of $Q$. So it acts trivially on $T_pX$. Choose generators of the maximal ideal of $\mathcal O_{X,p}$ that are eigenvectors. They are invariant, so $\widehat{\mathcal O}_{X,p}$ is generated by invariant elements, and a coordinate of $\Sigma$ of nonzero degree for this subgroup vanishes in $\widehat{\mathcal O}_{X,p}$, and hence in $\mathcal O_{X,p}$. The remaining coordinates give \eqref{eq:normalform}. For $Q\in B''$, the subgroup with exponents $(1,1,0,0)$ has pairings $0$, $0$, $2$, $2$, $2$ with the support. So all coordinates that are nonzero in $\widehat{\mathcal O}_{X,p}$ have pairing at least zero with it. The coordinate $a$ has the weight $(-1,-1,1,1)$, with pairing $-2$, so $a=0$.

Let $Q\in B'$. Then $\alpha\neq\beta$, since otherwise $(1,-1,0,0)$ occurs. The tangent space of the orbit of $p$ in the weight $\pm(1,-1,0,0)$ is one-dimensional, and it is spanned by the derivative of the corresponding elementary matrix. In the coordinates of $L$ this derivative is a commutator with $\operatorname{diag}(\alpha,\beta)$, so it is $\pm(\alpha-\beta)\neq0$ in the off-diagonal entry of $L$ of that weight. So we can choose $\Sigma$ inside the subspace where the two off-diagonal entries of $L$ vanish.
\end{proof}

The ordered monomials $x^iy^jz^kw^l$ of degree three are a basis of the degree three part of $\KQ$. Near $p$ the rank in degree three is $44$, so they are also a basis of the degree three part of the algebra \eqref{eq:normalform}. We compare coefficients in this basis.

\subsubsection*{The case $a=0$}
\begin{lemma}\label{lem:plane}
Let $R$ be a point of $X$ near $p$ at which $a=0$. Then $R$ lies in $\cQ\cup\mathcal F_1\cup\mathcal F_2\cup\mathcal G$.
\end{lemma}
\begin{proof}
Let $D$ be the algebra generated by $U$ with the relation $yx=\kappa xy+rx^2+sy^2$, and let $F=cx^2+dxy+by^2\in D_2$. Near $p$ the relation of $D$ is a nondegenerate tensor in $U\otimes U$ with nonzero alternating part. Its symmetric part is a product of two independent linear forms, or zero, or a square. So after a change of basis of $U$ the relation is one of
\[
yx=\lambda xy\ (\lambda\neq0,\pm1),\qquad yx=xy,\qquad yx=xy+x^2 .
\]
The space $D_3$ has dimension four, and it is spanned by the four ordered monomials in $x,y$, so it embeds in the degree three part of the algebra. Moving $z$ and $w$ past the relation of $D$ shows that $L$ and $N$ preserve this relation up to a scalar. So they define automorphisms of $D$. Comparing $(wz)t$ with $w(zt)$ for $t\in U$ gives
\begin{equation}\label{eq:planeF}
LN=NL,\qquad F\,t=(NL)(t)\,F .
\end{equation}

\emph{The case $yx=\lambda xy$, $\lambda\ne\pm1$.} An automorphism preserves or exchanges the lines $\K x$ and $\K y$, and exchanging them replaces $\lambda$ by $\lambda^{-1}$. So $L$ and $N$ are diagonal. If $F=0$, then $R=R_{Q'}$ for some $Q'\in T$. Suppose that $F\ne0$. For $M_i=x^iy^{2-i}$ we have
\[
M_i\,x=\lambda^{2-i}\,x\,M_i,\qquad M_i\,y=\lambda^{-i}\,y\,M_i ,
\]
and $\lambda^2,\lambda,1$ are distinct. So by \eqref{eq:planeF} only one of $c,d,b$ is nonzero, and the two eigenvalues of $NL$ are as displayed. These are the two conditions of Remark \ref{rem:CQ} for the weight of the term $F$ in the relation of $(z,w)$. So $R$ lies in $\mathcal F_1$ if $F$ is a multiple of $x^2$ or $y^2$, and in $\mathcal F_2$ if it is a multiple of $xy$.

\emph{The case $yx=xy$.} If $F\ne0$, then \eqref{eq:planeF} gives $N=L^{-1}$. If $L$ has distinct eigenvalues, we diagonalize it. The relation for $wz$ contains an arbitrary quadratic form in the commuting variables $x,y$, so $R$ lies in $\mathcal G$. In general $L$ is a limit of matrices with distinct eigenvalues, and we keep $F$ fixed and take the inverses for $N$. So $R$ lies in the closure $\mathcal G$. If $F=0$, then $(L,N)$ is a limit of pairs of commuting invertible matrices that are simultaneously diagonalizable, so $R\in\cQ$. Indeed, if $L$ and $N$ are not both scalar, then one of them is a polynomial in the other, and we approximate the other by matrices with distinct eigenvalues.

\emph{The case $yx=xy+x^2$.} The automorphisms of $D$ are the maps $x\mapsto lx$, $y\mapsto l(y+l'x)$. Let $L$ and $N$ have the parameters $(l,l')$ and $(n,n')$. Suppose that $F\neq0$. Comparing the terms with the highest power of $y$ in $Fx=ln\,xF$ gives $ln=1$. So $F$ commutes with $x$. Since $[xy,x]=x^3$ and $[y^2,x]=2x^2y+2x^3$, we get $F=cx^2$. Then $x^2y=(y-2x)x^2$ gives $l'+n'=-2$.

Now let $\varepsilon\ne0$ be small, and consider the relations
\[
yx=\lambda xy,\quad \lambda=1+\varepsilon,\qquad L_\varepsilon=\operatorname{diag}\bigl(l,\,l(1+\varepsilon l')\bigr),\qquad N_\varepsilon=\operatorname{diag}(n,n_\varepsilon),
\]
with the same $\nu$ and $F$, where $n_\varepsilon=n(1+\varepsilon n')$ if $F=0$, and $n_\varepsilon=\lambda^{-2}l^{-1}(1+\varepsilon l')^{-1}$ if $F\ne0$. In the second case $N_\varepsilon L_\varepsilon=\operatorname{diag}(1,\lambda^{-2})$. So by the first case these relations define a point of $\cQ$ if $F=0$, and of $\mathcal F_1$ if $F\neq0$. Substitute $y=Y+\varepsilon^{-1}x$. Then $Yx=\lambda xY+x^2$ and
\[
L_\varepsilon(Y)=l(1+\varepsilon l')Y+l\,l'x,\qquad N_\varepsilon(Y)=n_\varepsilon Y+\varepsilon^{-1}(n_\varepsilon-n)x .
\]
If $F\neq0$, then $n=l^{-1}$ and $\varepsilon^{-1}(n_\varepsilon-n)\to-n(2+l')=nn'$ as $\varepsilon\to0$. So in both cases the limit is $R$.
\end{proof}

\subsubsection*{The case $a\neq0$}
\begin{lemma}\label{lem:overlap}
Let $Q\in B'$ be a proper point with $\alpha+\beta\ne0$, and choose $\Sigma$ as in Lemma \ref{lem:normalform}. Let $W$ be an irreducible component of $X$ through $p$, with its reduced structure, on which $a$ is not identically zero. Then $W\subseteq\mathcal F_2$.
\end{lemma}
\begin{proof}
Write $L=\operatorname{diag}(A,B)$ and
\[
wx=\delta\,xw+h\,yw,\qquad wy=k\,xw+\rho\,yw .
\]
We compute in the local ring $\mathcal O_{W,p}$, which is a domain. At $p$ we have
\[
\kappa=1,\qquad A=\alpha,\qquad B=\beta,\qquad \nu=(\alpha\beta)^{-1},\qquad \delta=\alpha^{-1},\qquad \rho=\beta^{-1},
\]
and $a,b,c,d,r,s,h,k$ vanish.

\emph{First comparison.} In the equation $(zy)x=z(yx)$ the coefficients of $z^2w$, $xyz$, $x^2z$ and $y^2z$ give
\begin{gather*}
a(AB\nu-1)=0,\qquad A^2B^2ad=0,\\
A\bigl((B-A)r+A^2B\,ac\bigr)=0,\qquad B\bigl((A-B)s+AB^2\,ab\bigr)=0 .
\end{gather*}
Since $a\ne0$ in a domain, and $A-B$ is a unit, we get
\begin{equation}\label{eq:first}
AB\nu=1,\qquad d=0,\qquad r=\frac{A^2B}{A-B}\,ac,\qquad s=\frac{AB^2}{B-A}\,ab .
\end{equation}

\emph{Second comparison.} For a cubic word let the brackets $[\ ]$ denote the pair of its coefficients at $yzw$ and $y^3$. Using the relation for $yx$ once in $y\cdot yx$ and in $yx\cdot x$, we get
\[
[y^2x]=\bigl(a(1+\kappa B\rho),\,(1+\kappa)s\bigr)+r\,[yx^2],\qquad [yx^2]=(aBh,\,0)+s\,[y^2x].
\]
So with the unit $\Delta=1-rs$,
\[
[y^2x]=\Delta^{-1}\bigl(a(1+\kappa B\rho+rBh),\,(1+\kappa)s\bigr).
\]
The equation $(wz)x=w(zx)$ gives
\begin{equation}\label{eq:second}
\bigl(\nu(B-A)h,\,-Abh\bigr)+b\,[y^2x]-Ach\,[yx^2]=0 .
\end{equation}
In the first coordinate of \eqref{eq:second}, the terms that are divisible by $h$ have the sum $h$ times a unit, whose value at $p$ is $(\beta-\alpha)/(\alpha\beta)$. The remaining term is $ab(1+\kappa B\rho)/\Delta$. So $h=ab\,g$, where $g\in\mathcal O_{W,p}$ has the value $-2\alpha\beta/(\beta-\alpha)$ at $p$. By \eqref{eq:first} we have $s=ab\,\sigma$, where $\sigma$ has the value $\alpha\beta^2/(\beta-\alpha)$. The second coordinate of \eqref{eq:second} becomes
\[
ab^2\Bigl(-Ag+\frac{(1+\kappa)\sigma}{\Delta}-\frac{(1+\kappa)A\,a^2bc\,g\,\sigma^2}{\Delta}\Bigr)=0 .
\]
The value of the bracket at $p$ is
\[
\frac{2\alpha^2\beta+2\alpha\beta^2}{\beta-\alpha}=\frac{2\alpha\beta(\alpha+\beta)}{\beta-\alpha}\neq0 .
\]
So $ab^2=0$, and hence $b=0$. Since $d=0$, exchanging $x$ and $y$ preserves the form of the relations and replaces $a$ by $-\kappa^{-1}a$. So $c=0$ as well.

\emph{Conclusion.} Now $r=s=0$ by \eqref{eq:first}, and the first coordinate of \eqref{eq:second} gives $h=0$. By symmetry $k=0$. The coefficient of $zw^2$ in $w(yx)=(wy)x$ gives $a(\nu-\delta\rho)=0$, so $\nu=\delta\rho$. The remaining relations are
\begin{gather*}
yx=\kappa xy+a\,zw,\qquad wz=\nu zw,\qquad zx=Axz,\quad zy=Byz,\quad wx=\delta xw,\quad wy=\rho yw,\\
\text{with }AB\nu=1\text{ and }\nu=\delta\rho .
\end{gather*}
These are the relations of $\mathcal F_2$.
\end{proof}

So for $Q$ as in Lemma \ref{lem:overlap} no family over $\K[[t_1,t_2]]$ through $R_Q$ has the first-order terms $t_1e_\gamma+t_2e_\delta$, with $\gamma=(-1,-1,1,1)$ and $\delta=(0,2,-1,-1)$. Indeed, since $\GL(V)\times\Sigma\to\mathbb A$ is smooth at $(1,p)$, we can move such a family into $X$ by a change of basis over $\K[[t_1,t_2]]$ without changing its class in $\HH^2$. As $\K[[t_1,t_2]]$ is a domain, the family then lies in one component $W$ of $X$. But $a$ or $b$ vanishes on $W$, while their linear terms are nonzero multiples of $t_1$ and $t_2$. By symmetry the same holds for $(2,0,-1,-1)$ instead of $\delta$.

\begin{proof}[Proof of Proposition \ref{prop:two}]
Let $C$ be a component of $M$ through $p$. By Lemma \ref{lem:slice} it is the closure of $\GL(V)\cdot W$ for an irreducible component $W$ of $X$ through $p$. By Lemmas \ref{lem:normalform}, \ref{lem:plane} and \ref{lem:overlap}, a neighbourhood of $p$ in $W$ is contained in the union of the closed $\GL(V)$-stable subsets $\cQ,\mathcal F_1,\mathcal F_2,\mathcal G$. So $C$ is contained in one of them, and hence equal to it.
\end{proof}

\subsection{The components are distinct}\label{subsec:distinct}

\begin{proposition}\label{prop:distinct}
The component $\cQ$, the four components $\mathcal F_1,\mathcal F_2,\mathcal F_3^-,\mathcal G$, and the components defined by $\mathcal D_1$, $\mathcal D_2$, $\mathcal D_3$, $\mathcal D_5$, $\mathcal D_8$, by the two cosets of $\mathcal D_4$, by the two cosets of $\mathcal D_6$, by the coset $\zeta=1$ of $\mathcal D_7$ and by the cosets $\zeta\ne1$ of $\mathcal D_7$, are pairwise distinct. The two cosets of $\mathcal D_7$ with $\zeta\neq1$ define the same component.
\end{proposition}
\begin{proof}
If two of the families have the same closure after saturation by $\GL(V)$, then a general member of one is isomorphic to a general member of the other, since the saturation of a family is constructible and so contains a dense open subset of its closure. So we find invariants of general members. We use the identity component $H$ of the group of graded automorphisms. For general members it is the identity component of the subgroup of $\Gm^4$ that fixes the weights of all added terms: this subgroup acts on every member, and by the orbit dimensions in Table \ref{tab:ranks} and semicontinuity the automorphism group of a general member has the same dimension. An isomorphism carries the simultaneous eigenspaces of $H$ in $V$ to simultaneous eigenspaces.

\emph{Dimensions.} The dimension of the component and that of $H$ are $(18,4)$ for $\cQ$, $(18,2)$ for $\mathcal G$, $(17,3)$ for $\mathcal F_1,\mathcal F_2$, $(17,2)$ for $\mathcal F_3^-,\mathcal D_7,\mathcal D_8$, and $(16,2)$ for $\mathcal D_1,\dots,\mathcal D_6$. We compare the families within each group. When $\dim H=2$, the group $H$ is generated by the scalars and a one-parameter subgroup $\lambda\mapsto\operatorname{diag}(\lambda^{h_1},\dots,\lambda^{h_4})$, where $h$ is as follows.
\begin{center}\small
\begin{tabular}{|c|c|c||c|c|c|}
\hline
family & $h$ & eigenspaces & family & $h$ & eigenspaces\\\hline
$\mathcal F_3^-$ & $(0,1,-1,0)$ & $2,1,1$ & $\mathcal D_4$ & $(0,1,1,0)$ & $2,2$\\
$\mathcal D_1$ & $(0,1,-1,1)$ & $2,1,1$ & $\mathcal D_5$ & $(0,-2,-1,1)$ & $1,1,1,1$\\
$\mathcal D_2$ & $(0,1,2,-2)$ & $1,1,1,1$ & $\mathcal D_7$ & $(0,1,0,0)$ & $3,1$\\
$\mathcal D_3,\mathcal D_6$ & $(0,2,-1,1)$ & $1,1,1,1$ & $\mathcal D_8$ & $(0,0,-1,1)$ & $2,1,1$\\\hline
\end{tabular}
\end{center}

\emph{$\mathcal F_1$ and $\mathcal F_2$.} Here $H$ has four distinct eigenlines, so an isomorphism between general members maps each variable to a multiple of a variable. The added term is a square in $\mathcal F_1$ and a product of two different variables in $\mathcal F_2$.

\emph{$\mathcal F_3^-$, $\mathcal D_7$ and $\mathcal D_8$.} The dimensions of the eigenspaces separate $\mathcal D_7$ from the other two. For the others let $U$ be the two-dimensional eigenspace. For $\mathcal F_3^-$ it is $\langle x_1,x_4\rangle$, and $R\cap(U\otimes U)$ contains $x_4x_1+x_1x_4$. For $\mathcal D_8$ it is $\langle x_1,x_2\rangle$. A combination of the relations that lies in $U\otimes U$ does not involve the relations for $x_3x_1,x_4x_1,x_3x_2,x_4x_2$ and $x_4x_3$, and the relation for $x_2x_1$ contains $x_3x_4$ with a nonzero coefficient. So $R\cap(U\otimes U)=0$ for a general member of $\mathcal D_8$.

\emph{The cosets of $\mathcal D_7$.} The one-dimensional eigenspace is spanned by $x_2$. The equation $x_2w=\sigma(w)x_2$ defines an operator $\sigma$ on the three-dimensional eigenspace $\langle x_1,x_3,x_4\rangle$, which does not depend on the choice of $x_2$ in this eigenspace, and $\sigma=u^{-1}\operatorname{diag}(\zeta,\zeta^{-1},1)$. It is scalar if and only if $\zeta=1$. If $\zeta\ne1$, exchanging $x_1$ and $x_3$ maps the member with the parameters $(u,v,t_1,t_2,t_3)$ over the coset of $\zeta$ to the member with the parameters $(u,v^{-1},-v^{-1}t_1,t_3,t_2)$ over the coset of $\zeta^{-1}$.

\emph{$\mathcal D_1$ and $\mathcal D_4$.} The dimensions of the eigenspaces separate these from each other and from $\mathcal D_2,\mathcal D_3,\mathcal D_5,\mathcal D_6$. For $\mathcal D_4$ the eigenspaces are $\langle x_2,x_3\rangle$, on which $x_3x_2=\pm x_2x_3$ with the sign of the coset, and $\langle x_1,x_4\rangle$, on which $x_4x_1=q_{14}x_1x_4$ with $q_{14}\neq\pm1$ in general. So the two cosets are different.

\emph{$\mathcal D_2$, $\mathcal D_3$, $\mathcal D_5$ and $\mathcal D_6$.} An isomorphism between general members again maps variables to multiples of variables. General members of $\mathcal D_6$ have three modified relations and the others have two. In $\mathcal D_2$ both added terms are squares. In $\mathcal D_3$ the added terms are $x_1x_4$ and $x_1^2$, and in $\mathcal D_5$ they are $x_2x_4$ and $x_1^2$; so the variable that is squared occurs in the other term only for $\mathcal D_3$. For $\mathcal D_6$ the relations with a square added are those for $\{x_1,x_2\}$, with $x_4^2$, and for $\{x_3,x_4\}$, with $x_1^2$. So an isomorphism induces the identity or the permutation $(1\,4)(2\,3)$ on the variables. Both preserve $q_{12}/q_{34}=\pm1$, which is the sign of the coset.
\end{proof}

\subsection{Dimension at least three}
\begin{theorem}\label{thm:complete}
The components $C\ne\cQ$ with $d(C)\ge3$ are $\mathcal F_1$ and $\mathcal F_2$, with $d(C)=4$, and $\mathcal F_3^-$ and $\mathcal G$, with $d(C)=3$.
\end{theorem}
\begin{proof}
Let $C\ne\cQ$ be a component and let $Z$ be an irreducible component of $\{Q\in T:R_Q\in C\}$ of dimension $d(C)$. A general $Q\in Z$ is a proper point of a stratum of dimension at least $d(C)$, which does not depend on $Q$. Up to $S_4$, the strata of dimension at least three are those of Table \ref{tab:dim3}. So by Propositions \ref{prop:local} and \ref{prop:jordan}, $d(C)\ge3$ implies that $C$ is one of $\mathcal F_1,\mathcal F_2,\mathcal F_3^-,\mathcal G$. The strata of dimension at least four are the first three in the table, and there is none of dimension five. So $d(C)\ge4$ implies that $C$ is $\mathcal F_1$ or $\mathcal F_2$, and that $d(C)=4$.

Conversely, setting the coefficients of the added terms to zero shows that $d(C)\ge4$ for $\mathcal F_1$ and $\mathcal F_2$, and $d(C)\ge3$ for $\mathcal F_3^-$ and $\mathcal G$. The last two are different from $\mathcal F_1$ and $\mathcal F_2$ by Proposition \ref{prop:distinct}, so for them $d(C)=3$.
\end{proof}
Together with Propositions \ref{prop:ore}, \ref{prop:families} and \ref{prop:distinct} this proves Theorem \ref{thm:A}.

\subsection{Dimension two}\label{subsec:dim2}
The components with $d(C)=2$ are defined by the families of Table \ref{tab:dim2}.

\begin{table}[H]
\centering\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{|c|>{\raggedright\arraybackslash}p{2.3cm}|>{\raggedright\arraybackslash}p{3.9cm}|>{\raggedright\arraybackslash}p{4.2cm}|c|}
\hline
& weights & $(q_{12},q_{13},q_{14},q_{23},q_{24},q_{34})$ & modified relations & par.\\\hline
$\mathcal D_1=\mathcal F_4$ & $(2,-1,-1,0)$, $(2,0,-1,-1)$ & $(u,\allowbreak\,u^{-1},\allowbreak\,u,\allowbreak\,vu^{-4},\allowbreak\,u^2v^{-1},\allowbreak\,v)$ & $x_3x_2=q_{23}x_2x_3+t\,x_1^2$,\newline $x_4x_3=q_{34}x_3x_4+s\,x_1^2$ & 2\\\hline
$\mathcal D_2=\mathcal F_5$ & $(-1,2,-1,0)$, $(2,0,-1,-1)$ & $(u,\allowbreak\,u^6v,\allowbreak\,u^{-6}v^{-1},\allowbreak\,u,\allowbreak\,u^{-3},\allowbreak\,v)$ & $x_3x_1=q_{13}x_1x_3+t\,x_2^2$,\newline $x_4x_3=q_{34}x_3x_4+s\,x_1^2$ & 2\\\hline
$\mathcal D_3$ & $(1,-1,-1,1)$, $(2,0,-1,-1)$ & $(u^2v^2,\allowbreak\,u^{-1}v^{-1},\allowbreak\,uv,\allowbreak\,u^{-5}v^{-4},\allowbreak\,u,\allowbreak\,v)$ & $x_3x_2=q_{23}x_2x_3+t\,x_1x_4$,\newline $x_4x_3=q_{34}x_3x_4+s\,x_1^2$ & 2\\\hline
$\mathcal D_4$ & $(-1,1,-1,1)$, $(1,1,-1,-1)$ & $(u^{-1},\allowbreak\,vu^{-2},\allowbreak\,uv^{-1},\allowbreak\,1,\allowbreak\,u,\allowbreak\,v)$, and the coset with $q_{12},q_{13},q_{23}$ negated & $x_3x_1=q_{13}x_1x_3+t\,x_2x_4$,\newline $x_4x_3=q_{34}x_3x_4+s\,x_1x_2$ & 2\\\hline
$\mathcal D_5$ & $(-1,1,-1,1)$, $(2,0,-1,-1)$ & $(u^{-2},\allowbreak\,vu^{-3},\allowbreak\,u^3v^{-1},\allowbreak\,u,\allowbreak\,u^3,\allowbreak\,v)$ & $x_3x_1=q_{13}x_1x_3+t\,x_2x_4$,\newline $x_4x_3=q_{34}x_3x_4+s\,x_1^2$ & 2\\\hline
$\mathcal D_6$ & $(-1,-1,0,2)$, $(2,0,-1,-1)$ & $(\pm v,\allowbreak\,u,\allowbreak\,u^{-1},\allowbreak\,u^{-1}v^{-2},\allowbreak\,u,\allowbreak\,v)$ & $x_2x_1=q_{12}x_1x_2+t\,x_4^2$,\newline $x_4x_3=q_{34}x_3x_4+s\,x_1^2$,\newline $x_3x_2=q_{23}x_2x_3+\theta\,ts\,x_1x_4$ & 2\\\hline
$\mathcal D_7$ & $(-1,0,-1,2)$, $(-1,0,2,-1)$, $(2,0,-1,-1)$ & $(u^{-1},\allowbreak\,v,\allowbreak\,v^{-1},\allowbreak\,u,\allowbreak\,u,\allowbreak\,v)$, and the cosets with $q_{12},q_{23}$ times $\zeta$, $\zeta^3=1$ & $x_3x_1=q_{13}x_1x_3+t_1x_4^2$,\newline $x_4x_1=q_{14}x_1x_4+t_2x_3^2$,\newline $x_4x_3=q_{34}x_3x_4+t_3x_1^2$ & 3\\\hline
$\mathcal D_8$ & $(-1,-1,1,1)$, $(0,2,-1,-1)$, $(2,0,-1,-1)$ & $(-1,\allowbreak\,uv^{-1},\allowbreak\,vu^{-1},\allowbreak\,u^{-1},\allowbreak\,u,\allowbreak\,v)$ & $x_2x_1=-x_1x_2+t_1x_3x_4$,\newline $x_4x_3=q_{34}x_3x_4+t_2x_2^2+t_3x_1^2$, to first order in $t_1,t_2,t_3$ & 3\\\hline
\end{tabular}
\caption{Families with $d(C)=2$. All relations other than the modified ones are $x_jx_i=q_{ij}x_ix_j$; ``par.'' is the number of parameters after scaling by the torus. In $\mathcal D_6$, $\theta=(u^2v+1)/\bigl(uv^2(u^2v-1)\bigr)$ for $q_{12}=v$, where $u^2v\ne1$, and $\theta=-1/(uv^2)$ for $q_{12}=-v$. The exact relations of $\mathcal D_8$ are in Remark \ref{rem:D8}. In $\mathcal D_7$, $t_1t_2t_3$ is invariant under the torus.}\label{tab:dim2}
\end{table}

\begin{proposition}\label{prop:dim2}
\begin{enumerate}
\item Every member of $\mathcal D_1,\dots,\mathcal D_6$ is AS-regular, and so are a general member of $\mathcal D_7$ and the generic member of $\mathcal D_8$.
\item The families $\mathcal D_1,\dots,\mathcal D_8$ define eleven components $C$, and $d(C)=2$ for each of them.
\end{enumerate}
\end{proposition}
\begin{proof}
Part (1) follows from the Ore forms (Proposition \ref{prop:ore} and Remark \ref{rem:oreD}), and for $\mathcal D_8$ from Lemma \ref{lem:verygeneral}. The families define components by Proposition \ref{prop:families}, and there are eleven of them by Proposition \ref{prop:distinct}. Setting the coefficients of the added terms to zero shows that $d(C)\ge2$. If $d(C)\ge3$ for one of them, then by Theorem \ref{thm:complete} it would be one of $\mathcal F_1,\mathcal F_2,\mathcal F_3^-,\mathcal G$, which contradicts Proposition \ref{prop:distinct}.
\end{proof}

\begin{theorem}\label{thm:complete2}
There are exactly eleven components $C$ with $d(C)=2$. They are those defined by $\mathcal D_1,\dots,\mathcal D_8$.
\end{theorem}
\begin{proof}
Let $C$ be a component with $d(C)=2$, and let $Z$ be an irreducible component of $\{Q\in T:R_Q\in C\}$ of dimension two. A general $Q\in Z$ is a proper point of a stratum $B\supseteq Z$ that does not depend on $Q$. If $\dim B\ge3$, then by Propositions \ref{prop:local} and \ref{prop:jordan} the component $C$ is one of $\cQ,\mathcal F_1,\mathcal F_2,\mathcal F_3^-,\mathcal G$, and $d(C)\geq3$ by Theorem \ref{thm:complete}. So $\dim B=2$ and $B=Z$. Hence $C$ contains $R_Q$ for a general point $Q$ of a stratum of dimension two. By Propositions \ref{prop:local} and \ref{prop:two}, $C$ is one of the components in Table \ref{tab:strata2}. Since $d(C)=2$, it is not one of $\cQ,\mathcal F_1,\mathcal F_2,\mathcal F_3^-,\mathcal G$, so it is one of the components defined by $\mathcal D_1,\dots,\mathcal D_8$. There are eleven of these, and they have $d(C)=2$, by Proposition \ref{prop:dim2}.
\end{proof}
This proves Theorem \ref{thm:B}.
\begin{remark}[the pole of $\theta$]\label{rem:poleC}
Let $\gamma=(-1,-1,0,2)$ and $\delta=(2,0,-1,-1)$ be the weights of $\mathcal D_6$. For $q_{12}=v$ and $ts\ne0$, the pair extends to a flat family, with a suitable $\theta$, if and only if $u^2v\ne1$.
\begin{itemize}
\item The substratum $u^2v=1$ is exactly where $\gamma+\delta=(1,-1,-1,1)$ occurs. Its only representative is the term $x_1x_4$ in the relation of $(2,3)$.
\item There this term is a cocycle, so it can no longer cancel the obstruction $[e_\gamma,e_\delta]$, and the pair is obstructed for every $\theta$. This is the situation of Proposition \ref{prop:T6}, up to $S_4$.
\item The naive family ($\theta=0$) is flat only on $u^2v=-1$.
\end{itemize}
For $q_{12}=-v$ there is no such substratum. The weight $\gamma+\delta$ never occurs, and $\theta=-1/(uv^2)$ is regular on the whole stratum.
\end{remark}
\begin{remark}[$\mathcal D_8$ explicitly]\label{rem:D8}
Let $Q=(-1,uv^{-1},vu^{-1},u^{-1},u,v)$ and put
\[
m=\frac{t_1t_2}{2v},\qquad n=\frac{t_1t_3}{2v},\qquad r=mn .
\]
For $r\ne1$ the following relations define $\mathcal D_8$:
\begin{align*}
x_2x_1&=-x_1x_2+t_1x_3x_4,\\
x_3x_1&=\frac{u}{v(1-r)}\,x_1x_3-\frac{m}{u(1-r)}\,x_2x_3,\\
x_4x_1&=\frac vu\,x_1x_4+\frac{vm}{u}\,x_2x_4,\\
x_3x_2&=\frac{1}{u(1-r)}\,x_2x_3-\frac{un}{v(1-r)}\,x_1x_3,\\
x_4x_2&=u\,x_2x_4+un\,x_1x_4,\\
x_4x_3&=v(1+r)\,x_3x_4+t_2x_2^2+t_3x_1^2 .
\end{align*}
An exact computation over $\mathbb Q(u,v,t_1,t_2,t_3)$ shows that the generic member lies in $M$. Since $M$ is closed, the whole family does. At $t_1=t_2=t_3=0$ it is $\KQ$, and its first-order terms there are the unit terms of the three weights.
\begin{itemize}
\item The corrections $m$, $n$ and $r$ have the weights $\pm(1,-1,0,0)$ and $0$. If two of the three coefficients are zero, there are no corrections.
\item Under the torus, $t_1^2t_2t_3$ is invariant. A general member can be scaled so that $t_2=t_3=-1$.
\item Every member has $q_{12}=-1$ in this presentation. The same three weights occur on the stratum $B'$, where $q_{12}=1$, but there they do not define a component (Proposition \ref{prop:two}).
\end{itemize}
\end{remark}
\subsection{A conjecture for all strata}\label{subsec:conj}
The results above suggest a combinatorial description of the components through $R_Q$ for every $Q$. Let $S$ be the support of $Q$. For $S'\subseteq S$ let $B$ be the connected component of $\overline T_{S'}$ that contains $Q$. We call $S'$ \emph{admissible} at $Q$ if for some dense open subset $B^\circ\subseteq B$ there is a $\Gm^4$-equivariant family in $M$, over a neighbourhood of $B^\circ\times\{0\}$ in $B^\circ\times\bigoplus_{\gamma\in S'}\HH^2_{0,\gamma}$, of the form
\[
R_{Q'}+\sum_{\gamma\in S'}\sum_\nu t_{\gamma,\nu}\,e_{\gamma,\nu}+(\text{terms of higher order in }t).
\]
Here $e_{\gamma,1},e_{\gamma,2},\dots$ are the unit terms of weight $\gamma$ (three if $\gamma=e_k-e_l$, and one otherwise), and $\HH^2_{0,\gamma}$ is the space that they span, which does not depend on $Q'$. The notation is that of \eqref{eq:unitfamily}. So the member of the family over $(Q',t)$ is given by the six relations
\[
x_jx_i=q'_{ij}\,x_ix_j+\sum t_{\gamma,\nu}\,m_{\gamma,\nu}+(\text{quadratic terms with coefficients of order}\ge2\text{ in }t)\qquad(i<j),
\]
where the sum is over the unit terms $e_{\gamma,\nu}$ with $\gamma\in S'$ that consist of the pair $(i,j)$ and a monomial $m_{\gamma,\nu}$. The closure in $M$ of the $\GL(V)$-saturation of such a family is irreducible. It contains $R_Q$, even if $Q\notin B^\circ$, because it contains $R_{Q'}$ for all $Q'\in B$.

\begin{conjecture}[combinatorial description]\label{conj:combinatorial}
For every $Q\in T$, the components of $M$ through $R_Q$ are the maximal elements, with respect to inclusion, among the closures of the $\GL(V)$-saturations of the families for the admissible subsets $S'$ of the support of $Q$.
\end{conjecture}
For $S'=\varnothing$ we get $\cQ$. The correction terms of $\mathcal D_6$ and $\mathcal D_8$ are terms of higher order. The conjecture says that obstructions only exclude combinations of weights, and never produce components of a new kind. By Propositions \ref{prop:local}, \ref{prop:jordan} and \ref{prop:two} it holds at the general points of all strata of dimension at least two. We have not studied the strata of dimension zero and one systematically. If the hypotheses of Theorem \ref{thm:germ} are satisfied at $Q$, and the $J_i$-families can be chosen in the equivariant form above, then the conjecture holds at $Q$.

%======================================================================
\appendix
\section{The weights and their characters}\label{app:weights}

Tables \ref{tab:w1}--\ref{tab:w3} list the $31$ weights by type. For each weight $\gamma$ they give the number of unit terms of weight $\gamma$, which is $\dim K^2_\gamma$, the characters of $T$ that must take the value $1$ for $\gamma$ to occur, written as equations (Remark \ref{rem:CQ}), and the unit terms. Recall that the unit term $(ij){:}\,x_kx_l$ adds the monomial $x_kx_l$ to the relation of the pair $(i,j)$.

\begin{table}[H]
\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{|c|c|l|l|}
\hline
$\gamma$ & \# & conditions & unit terms\\\hline
$(0,0,0,0)$ & 6 & (none) & $(12){:}\,x_1x_2$, $(13){:}\,x_1x_3$, $(14){:}\,x_1x_4$,\\
&&& $(23){:}\,x_2x_3$, $(24){:}\,x_2x_4$, $(34){:}\,x_3x_4$\\\hline
$(1,0,0,-1)$ & 3 & $q_{14}=1$, $q_{12}q_{24}=1$, $q_{13}q_{34}=1$ & $(14){:}\,x_1x_1$, $(24){:}\,x_1x_2$, $(34){:}\,x_1x_3$\\
$(1,0,-1,0)$ & 3 & $q_{13}=1$, $q_{12}q_{23}=1$, $q_{14}=q_{34}$ & $(13){:}\,x_1x_1$, $(23){:}\,x_1x_2$, $(34){:}\,x_1x_4$\\
$(1,-1,0,0)$ & 3 & $q_{12}=1$, $q_{13}=q_{23}$, $q_{14}=q_{24}$ & $(12){:}\,x_1x_1$, $(23){:}\,x_1x_3$, $(24){:}\,x_1x_4$\\
$(0,1,0,-1)$ & 3 & $q_{14}=q_{12}$, $q_{24}=1$, $q_{23}q_{34}=1$ & $(14){:}\,x_1x_2$, $(24){:}\,x_2x_2$, $(34){:}\,x_2x_3$\\
$(0,1,-1,0)$ & 3 & $q_{13}=q_{12}$, $q_{23}=1$, $q_{24}=q_{34}$ & $(13){:}\,x_1x_2$, $(23){:}\,x_2x_2$, $(34){:}\,x_2x_4$\\
$(0,0,1,-1)$ & 3 & $q_{14}=q_{13}$, $q_{24}=q_{23}$, $q_{34}=1$ & $(14){:}\,x_1x_3$, $(24){:}\,x_2x_3$, $(34){:}\,x_3x_3$\\
$(0,0,-1,1)$ & 3 & $q_{13}=q_{14}$, $q_{23}=q_{24}$, $q_{34}=1$ & $(13){:}\,x_1x_4$, $(23){:}\,x_2x_4$, $(34){:}\,x_4x_4$\\
$(0,-1,1,0)$ & 3 & $q_{12}=q_{13}$, $q_{23}=1$, $q_{34}=q_{24}$ & $(12){:}\,x_1x_3$, $(23){:}\,x_3x_3$, $(24){:}\,x_3x_4$\\
$(0,-1,0,1)$ & 3 & $q_{12}=q_{14}$, $q_{23}q_{34}=1$, $q_{24}=1$ & $(12){:}\,x_1x_4$, $(23){:}\,x_3x_4$, $(24){:}\,x_4x_4$\\
$(-1,1,0,0)$ & 3 & $q_{12}=1$, $q_{23}=q_{13}$, $q_{24}=q_{14}$ & $(12){:}\,x_2x_2$, $(13){:}\,x_2x_3$, $(14){:}\,x_2x_4$\\
$(-1,0,1,0)$ & 3 & $q_{12}q_{23}=1$, $q_{13}=1$, $q_{34}=q_{14}$ & $(12){:}\,x_2x_3$, $(13){:}\,x_3x_3$, $(14){:}\,x_3x_4$\\
$(-1,0,0,1)$ & 3 & $q_{12}q_{24}=1$, $q_{13}q_{34}=1$, $q_{14}=1$ & $(12){:}\,x_2x_4$, $(13){:}\,x_3x_4$, $(14){:}\,x_4x_4$\\
\hline
\end{tabular}
\caption{The weight $0$ and the $12$ weights $e_k-e_l$.}\label{tab:w1}
\end{table}

\begin{table}[H]
\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{|c|c|l|l|}
\hline
$\gamma$ & \# & conditions & unit terms\\\hline
$(1,1,-1,-1)$ & 1 & $q_{13}q_{14}=q_{12}$, $q_{12}q_{23}q_{24}=1$ & $(34){:}\,x_1x_2$\\
$(1,-1,1,-1)$ & 1 & $q_{12}q_{14}=q_{13}$, $q_{13}q_{34}=q_{23}$ & $(24){:}\,x_1x_3$\\
$(1,-1,-1,1)$ & 1 & $q_{12}q_{13}=q_{14}$, $q_{14}=q_{24}q_{34}$ & $(23){:}\,x_1x_4$\\
$(-1,1,1,-1)$ & 1 & $q_{24}=q_{12}q_{23}$, $q_{23}q_{34}=q_{13}$ & $(14){:}\,x_2x_3$\\
$(-1,1,-1,1)$ & 1 & $q_{23}=q_{12}q_{24}$, $q_{24}=q_{14}q_{34}$ & $(13){:}\,x_2x_4$\\
$(-1,-1,1,1)$ & 1 & $q_{13}q_{23}q_{34}=1$, $q_{34}=q_{14}q_{24}$ & $(12){:}\,x_3x_4$\\
\hline
\end{tabular}
\caption{The $6$ weights $e_k+e_l-e_i-e_j$.}\label{tab:w2}
\end{table}

\begin{table}[H]
\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{|c|c|l|l|}
\hline
$\gamma$ & \# & conditions & unit terms\\\hline
$(2,0,-1,-1)$ & 1 & $q_{13}q_{14}=1$, $q_{12}^{2}q_{23}q_{24}=1$ & $(34){:}\,x_1x_1$\\
$(2,-1,0,-1)$ & 1 & $q_{12}q_{14}=1$, $q_{13}^{2}q_{34}=q_{23}$ & $(24){:}\,x_1x_1$\\
$(2,-1,-1,0)$ & 1 & $q_{12}q_{13}=1$, $q_{14}^{2}=q_{24}q_{34}$ & $(23){:}\,x_1x_1$\\
$(0,2,-1,-1)$ & 1 & $q_{13}q_{14}=q_{12}^{2}$, $q_{23}q_{24}=1$ & $(34){:}\,x_2x_2$\\
$(0,-1,2,-1)$ & 1 & $q_{12}q_{14}=q_{13}^{2}$, $q_{34}=q_{23}$ & $(24){:}\,x_3x_3$\\
$(0,-1,-1,2)$ & 1 & $q_{12}q_{13}=q_{14}^{2}$, $q_{24}q_{34}=1$ & $(23){:}\,x_4x_4$\\
$(-1,2,0,-1)$ & 1 & $q_{24}=q_{12}$, $q_{23}^{2}q_{34}=q_{13}$ & $(14){:}\,x_2x_2$\\
$(-1,2,-1,0)$ & 1 & $q_{23}=q_{12}$, $q_{24}^{2}=q_{14}q_{34}$ & $(13){:}\,x_2x_2$\\
$(-1,0,2,-1)$ & 1 & $q_{24}=q_{12}q_{23}^{2}$, $q_{34}=q_{13}$ & $(14){:}\,x_3x_3$\\
$(-1,0,-1,2)$ & 1 & $q_{23}=q_{12}q_{24}^{2}$, $q_{14}q_{34}=1$ & $(13){:}\,x_4x_4$\\
$(-1,-1,2,0)$ & 1 & $q_{13}q_{23}=1$, $q_{34}^{2}=q_{14}q_{24}$ & $(12){:}\,x_3x_3$\\
$(-1,-1,0,2)$ & 1 & $q_{13}q_{23}q_{34}^{2}=1$, $q_{14}q_{24}=1$ & $(12){:}\,x_4x_4$\\
\hline
\end{tabular}
\caption{The $12$ weights $2e_k-e_i-e_j$.}\label{tab:w3}
\end{table}

\section{Computations}
\label{app:comp}
The computations use Macaulay2, Magma, GAP and Python.
\begin{itemize}
\item The stratification of $T$ (Section \ref{sec:strata}) was first computed, by the lattices $M_S$, with the second author's Macaulay2 code \cite{Rav}; see also \cite{NookalaThesis} and Remark \ref{rem:latticecount}. The list of connected components used here is computed in \cite{kqcomponents}.
\item Kodaira--Spencer maps of the families were also computed with F\'elix LaRoche's GAP code \cite{dblp}.
\item The remaining computations are in Magma, Macaulay2 and Python, in the repository \cite{kqcomponents}. A table there gives the script, the output and the field of definition for each computational statement in this paper. 
\end{itemize}
The following are exact, over $\mathbb Z$, over the function field of the stratum, or at explicit points over $\mathbb Q$ or a cyclotomic field:
\begin{itemize}
\item $\HH^2(A)_{0,\gamma}$ for all $31$ weights at the generic point of each of the $2105$ strata (Remark \ref{rem:hh2check}), and the counts in Tables \ref{tab:branches} and \ref{tab:strata};
\item the strata of dimension two in Table \ref{tab:strata2}. As a check, for each of the $244$ sets of two or three weights whose characters have rank four, the number of the $162$ strata on which these weights occur is the number of connected components of the subgroup that they define;
\item single-weight flatness and all pairwise obstructions by the direct test;
\item the tangent spaces and orbits of Table \ref{tab:ranks};
\item for Section \ref{subsec:jordan}: the obstruction rank $3$ for the opposite pair, single-weight flatness, $\dim\HH^2_0=12$, and Lemma \ref{lem:obJ} over $\mathbb Q(q_{12},q_{13},q_{23})$;
\item the rank $44$ in degree three for the generic member of each of $\mathcal D_1,\dots,\mathcal D_7$, including the correction for $\mathcal D_6$, and Remark \ref{rem:poleC};
\item the Ore forms of Proposition \ref{prop:ore} and Remark \ref{rem:oreD}: for each of the $24$ orderings, the diamond lemma for a triangular presentation reduces flatness to $\sigma$ being an automorphism of the base and $\delta$ a $\sigma$-derivation, and these conditions were checked over $\mathbb Q(Q,t,s)$;
\item the Hilbert functions of $A_3$ and of $\mathcal D_7$ through degrees $6$ and $5$, at two rational points of the stratum;
\item Lemma \ref{lem:phi} on all $2640$ generators, and the closed form of Theorem \ref{thm:grimbracket} against the direct composition for all $3600$ pairs, over $\mathbb Z[q_{kl}^{\pm1}]$;
\item Proposition \ref{prop:grimHH2}, for all $6120$ pairs of inputs and outputs, over $\mathbb Z[q_{kl}^{\pm1}]$; the sign changes of Theorem \ref{thm:logbracket} on all $2105$ strata; and Corollary \ref{cor:cross}, in all $8232$ cases (stratum, unit term);
\item the direct test of Section \ref{subsec:direct}, which agrees with Corollary \ref{cor:obranks} in all cases;
\item for $\mathcal D_8$ (Remark \ref{rem:D8}): the rank in degree three over $\mathbb Q(u,v,t_1,t_2,t_3)$, and the Hilbert function through degree $5$ at three points;
\end{itemize}
Theorem \ref{thm:germ} and Proposition \ref{prop:two} are proved without computer calculations, apart from the list of strata, the properties of the families, and Theorem \ref{thm:logbracket}. As a check, we computed the quadratic equations of the tangent cone directly from the rank condition that defines $M$, at one random point modulo a large prime of each stratum of dimension at least two except $B''$ and the Jordan stratum. They agree with the ideal $K$ in the proof of Theorem \ref{thm:germ}. We also checked by a direct computation of the same kind that at a random point of $B'$ the pair $(-1,-1,1,1)$, $(0,2,-1,-1)$ lifts to second order but not to third order.

\section{Comparison with the classification}\label{app:classif}
Exact membership tests show that each of our families, over its parameter field, lies in the following maximal family of \cite{IngallsKAS4}. We write $F_n^{\rm Ing}$ for the family $F_n$ of that paper. The number in parentheses is the Nakayama stratum there: that of the generic Nakayama automorphism, which equals that of the $\KQ$ limits.
\begin{itemize}
\item $\mathcal F_1$ is $F_3^{\rm Ing}$ (7), and $\mathcal F_2$ is $F_{11}^{\rm Ing}$ (42).
\item $\mathcal G$ is $F_{81}^{\rm Ing}$ (112), and its subfamily $\mathcal F_3^+$ lies in it. The family $\mathcal F_3^-$ is $F_{84}^{\rm Ing}$ (114).
\item $\mathcal D_1$ is $F_{60}^{\rm Ing}$ (90), $\mathcal D_2$ is $F_{10}^{\rm Ing}$ (21), $\mathcal D_3$ is $F_{22}^{\rm Ing}$ (66) and $\mathcal D_5$ is $F_{21}^{\rm Ing}$ (66).
\item $\mathcal D_6$ is $F_{20}^{\rm Ing}$ (66) for $q_{12}=v$, and $F_{19}^{\rm Ing}$ (52) for $q_{12}=-v$.
\item $\mathcal D_7$ is $F_{15}^{\rm Ing}$ (46) on its two twisted cosets.
\end{itemize}
The other families are not among the maximal families of \cite{IngallsKAS4}, because their Nakayama automorphisms lie in strata that are not computed there, or only partly:
\begin{itemize}
\item $\mathcal D_4$, both cosets (stratum 124), and $\mathcal D_7$ on its untwisted coset (stratum 125);
\item $\mathcal D_8$ (stratum 114). This stratum was only partly computed in \cite{IngallsKAS4}. The family $F_{84}^{\rm Ing}$, which is $\mathcal F_3^-$, was found in a computed part of it. The family $\mathcal D_8$ is a different component (Proposition \ref{prop:distinct}). It lies on the component \texttt{st114\_222\_6} of the decomposed part of that stratum, which \cite{IngallsKAS4} leaves unclassified. This component is a variety of twisted superpotentials with varying Nakayama automorphism. The superpotentials of the members of $\mathcal D_8$, including their scalar multiples, and their translates under the subgroup $\GL_2\times\Gm^2$ of $\GL(V)$ that centralizes the generic Nakayama automorphism are dense in this component. Indeed, at two rational points its tangent space has dimension $8$, and it is spanned by the derivatives of the family, of the scalar and of the group action. So the generic member of that component is AS-regular.
\end{itemize}
Conversely, suppose that a family of \cite{IngallsKAS4} is dense, up to the action of $\GL(V)$, in a component $C$ with $d(C)\ge2$. By Theorems \ref{thm:A} and \ref{thm:B}, $C$ is $\cQ$ or one of the components listed here.

\section*{Acknowledgements}
We thank Vishal Bhatoy and F\'elix LaRoche for the collaboration \cite{BILN}, and F\'elix LaRoche for his code \cite{dblp}. Most of the exact computations, and parts of the text, were done with the AI system Claude, developed by Anthropic, used as a coding assistant (Claude Code) and as a chat assistant. A draft of the paper and the code repository were reviewed with the AI system ChatGPT, developed by OpenAI, and we corrected several statements and proofs as a result. The proof of completeness in dimension two (Theorems \ref{thm:germ} and \ref{thm:complete2} and Proposition \ref{prop:two}) was first proposed by ChatGPT in one of these reviews. We checked it with Claude and by the independent computations described in Appendix \ref{app:comp}. The authors take responsibility for the contents. The first author was supported by a Discovery Grant from the Natural Sciences and Engineering Research Council of Canada (NSERC).

\bibliographystyle{alpha}
\bibliography{bibliography}
\end{document}